\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Novikov–Shubin exponents over free groups, critical inverse pairs and Loewy length}}
\title[Singular exponents over free groups]{Novikov--Shubin exponents over free groups, critical inverse pairs and Loewy length}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
The three largest finite singular exponents over virtually free groups are $3/2$, $4/3$ and $6/5$. Every $12/n$ with $n\ge8$ occurs for an integral scalar polynomial in two free generators. The gap theorem extends to rectangular rational expressions in free semicircular and Haar variables with intermediate Moore--Penrose inverses.

Every exponent in $(1,6/5]$ comes from a pair of irreducible critical inverses. For pairs inequivalent even after reversal and adjunction the only values are $6/5$ and $12/11$. Even the full sequence of even radial pole orders need not distinguish these values. For rectangular pencils in free semicircular variables and sums of independent Haar letters of multiplicity at least two, the exponent is $2/(k+1)$ for a Loewy length $k$. A finite absolute moment of order $3/2$ forces boundedness and exponential convergence of the word expansion in operator norm.
\end{abstract}
\maketitle
We measure the spectrum of $|T|$ above its kernel. Passing to $T^*T$ halves the exponent. The Fourier criterion detects boundedness, the critical blocks determine the largest finite exponents, and rectangular reduction gives a separate exact formula in the pencil case.

The distinction between the first two exponents and the third can be read from a truncated moment. For a rational matrix $X$ let $T(R)$ denote the trace of $|X|^{6/5}1_{[0,R]}(|X|)$. If $X$ is unbounded, then
\[
 T(\infty)<\infty\ \Longrightarrow\
 \operatorname{Tr}_{\tau}1_{(R,\infty)}(|X|)
 \sim cR^{-4/3}\quad\text{or}\quad cR^{-3/2}.
\]
At exponent $6/5$ the truncated moment is asymptotic to $(6c/5)\log R$. These assertions follow by integration by parts from Theorem~\ref{p40:exponents} and Corollary~\ref{p34:both}. In particular a growth bound $o(\log R)$ for this moment implies that the full moment is finite.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:40]{The sharp moment criterion and the Fourier expansion} & \pageref{part:40}\\
II. & \hyperref[part:34]{The largest exponents and the two critical factors} & \pageref{part:34}\\
III. & \hyperref[part:unitIII]{Critical inverse pairs and the boundary test} & \pageref{part:unitIII}\\
IV. & \hyperref[part:unitIV]{Rectangular pencils and the Loewy filtration} & \pageref{part:unitIV}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{The sharp moment criterion and the Fourier expansion}{40}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p40:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p40:#1}, \hyperref[p40:proof:#1]{proof on p.~\pageref*{p40:proof:#1}}}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\TT}{\mathcal T}
\newcommand{\tfracp}{\tfrac32}
\newcommand{\HH}{\mathcal H}
\newcommand{\al}{\alpha}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ga}{\Gamma}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\smin}{s_{\min}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\section{The threshold}\label{p40:sec1}

Take a finite free family consisting of Haar unitaries and standard semicircular variables in a tracial von Neumann algebra with faithful normal tracial state $\tau$. Either part may be empty. Write $\M$ for the generated von Neumann algebra and $\A$ for the generated unital $C^*$-algebra. Form matrices from these variables and complex constants by addition, multiplication, taking adjoints, taking blocks and taking Moore--Penrose inverses. All operations are in the affiliated algebra, using the closed extensions. The inverse $T^\dagger$ inverts the nonzero singular values and vanishes on the orthogonal complement of the range. These expressions will be called rational functions here. Use $\TT=\Tr\otimes\tau$ with ordinary matrix trace.

\begin{maintheorem}\label{p40:threshold}
For any such rectangular matrix $X$,
\[
         \TT(|X|^{3/2})<\infty
           \quad\Longleftrightarrow\quad X\text{ is bounded}
           \quad\Longleftrightarrow\quad X\text{ has entries in }\A .
\]
In this case truncating the reduced word expansion at length $n$ gives operator norm error $O(e^{-c n})$ for some $c>0$. The exponent $3/2$ cannot be decreased even in the separate Haar and semicircular settings.
\end{maintheorem}

The condition is on the final output. For example $X$ may be a single linear combination of entries of an inverse for which none of the entries in the combination has a first moment.

\begin{maintheorem}\label{p40:exponents}
For every rational matrix $T$ there is a gap above zero in the singular spectrum or
\begin{equation}\label{p40:power}
           \TT(1_{(0,s]}(|T|))\sim c s^\alpha,\qquad
             c>0,\quad \alpha\in\mathbb Q,\quad 0<\alpha\le3/2.
\end{equation}
Equivalently every unbounded rational matrix $X$ has
$\TT(1_{(R,\infty)}(|X|))\sim cR^{-\alpha}$ with the same restrictions. For a self-adjoint rational matrix at any nonisolated point $\lambda$ of its spectrum, \eqref{p40:power} holds with $|T|$ replaced by $|T-\lambda I|$.
\end{maintheorem}

For group matrices we use the Novikov--Shubin exponent of the singular variable. The exponent for $T^*T$ is half this number. In particular if $B$ is a positive group matrix, applying the theorem to $B$ itself gives the bound $3/2$ on its positive spectral mass exponent.

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Question}&\textbf{Result and proof}\\\midrule
Which moment suffices?&Theorem~\go{threshold} and Proposition~\go{mass} give the threshold and a refinement.\\
Why does a moment imply a norm bound?&Lemmas~\go{hankel} and \go{ball} compare a finite rank matrix with a bound on word coefficients.\\
Which singular exponents occur?&Theorem~\go{exponents} uses Lemma~\go{algebraic}. Theorem~\go{products} and Corollary~\go{cusp} give the product formula and the integral examples.\\
What does this imply for spectra?&Corollary~\go{scalarann} treats both sides of a spectral annulus.\\
How much group structure is needed?&Corollary~\go{virt} treats virtually free groups and the two-generator examples.\\
\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\draw[->] (0,0)--(10.25,0) node[below] {$p$};
\draw[->] (0,0)--(0,3.45) node[above] {$6/p-3$};
\foreach \h in {1,2,3}{\draw[black!23] (0,\h)--(10,\h);\node[left] at (0,\h) {$\h$};}
\draw[line width=1.05pt,MidnightBlue,domain=1:2,samples=100] plot ({10*(\x-1)},{6/\x-3});
\foreach \a/\b/\lab in {0/3/1,2/2/{6/5},5/1/{3/2},10/0/2}{
\draw[densely dashed,teal] (\a,0)--(\a,\b);
\fill[BrickRed] (\a,\b) circle (1.7pt);
\node[below] at (\a,0) {$\lab$};}
\node[anchor=west] at (5.35,2.33) {Quadratic growth excluded};
\node[anchor=west] at (5.35,1.35) {Linear growth excluded};
\end{tikzpicture}
\caption{For $p<2$ the squared Fourier mass in a word ball is little-oh of the power on the curve. A rational generating function permits only a positive integer order of growth in the unbounded case. The strict estimate excludes equality at both thresholds.}\label{p40:curve}
\end{figure}

Linnell \cite[Theorem 1.1]{b40-lin} characterizes the division closure for free groups by finite rank conditions and identifies its bounded part. Miyagawa \cite[Theorems 1.1 and 1.2]{b40-miy} proves related commutator criteria for free semicircular variables. Rationality of the exponents is closely related to the algebraic Cauchy transform results of Sauer \cite{b40-sau} and Shlyakhtenko and Skoufranis \cite{b40-ss}. Here the finite rank argument is used before boundedness is known. A bound of order $o(n)$ on the squared mass of a word ball rules out every unbounded possibility.

\section{A finite rank matrix for an integrable output}\label{p40:sec2}

Use two inverse letters per Haar generator and one self-inverse \emph{index} per semicircular variable. Denote index reversal by $a\mapsto\bar a$. Write $w^\vee$ for reversal of a word followed by reversal of each index. A reduced word forbids adjacent mutually inverse Haar letters. Repeated semicircular indices are allowed. Use the Hilbert basis $e_w$ of these words, including the empty word. Let $L_a,R_a$ prepend and append $a$, respectively, giving zero if the result is forbidden.

The left operators $L_a+L_{\bar a}^*$ realize the variables and their adjoints in the vacuum representation. More explicitly the word polynomial $W_w$ has the expansion
\begin{equation}\label{p40:wick}
                  W_w=\sum_{w=uv} L_u L_{v^\vee}^* ,
\end{equation}
where $L_u$ prepends the whole word. To verify this, multiply by a letter on the left. On a nonempty word the product is the word with that letter prepended when allowed, plus the shortened word when the first letter cancels. For a semicircular repetition both terms occur. This follows from $L_a^*L_b=0$ for distinct letters and from the initial projection of $L_a$ for equal letters. It is the unitary reduction rule and the recurrence for the monic Chebyshev polynomials of the second kind on the semicircle. Thus alternating products of centered polynomials in distinct generators have zero vacuum mean, since each centered factor is a sum of nonempty words on its own generator. This proves the asserted free model. We have $W_w e_\varnothing=e_w$ and $W_w^*=W_{w^\vee}$.

For $x\in L^1(\M)$ set $c_w=\tau(W_w^*x)$ and extend by zero to all forbidden strings. All entries $\langle x e_v,e_u\rangle$ below mean the trace pairing $\tau(W_u^* x W_v)$ even for unbounded $x$.

\begin{lemma}\label{p40:hankel}
For every integrable scalar rational function $x$, the infinite matrix $(c_{uv})_{u,v}$ on all strings has finite rank. Consequently
\[
                        \sum_{n\ge0}\left(\sum_{|w|=n}|c_w|^2\right)z^n
\]
is rational.
\end{lemma}
\begin{proof}\pf{hankel}
The commutators of each generator with $R_a$ and $R_a^*$ have finite rank. On input words of length at least two the two ends act independently. The product rule and $[B^{-1},R]=-B^{-1}[B,R]B^{-1}$ give rank bounds for bounded expressions with bounded ordinary inverses. For matrices use right operators repeated along the diagonal on each side. The bounds depend on the expression alone.

Replace each Moore--Penrose inverse, with its own positive parameter $u$, by $(B^*B+uI)^{-1}B^*$. Send the parameters to zero successively from the innermost operations outward. At each step the convergence is in measure, by singular calculus and continuity of addition and multiplication in the affiliated algebra. With the outer parameters fixed, inversion there is continuous since the inverses are bounded by $1/u$. On the final scalar output $y$ apply the additional operation $y(1+t y^*y)^{-1}$, $t>0$. The resulting bounded expressions have a common commutator rank bound independent of every parameter. The final operation gives norm at most $1/(2\sqrt t)$, so the successive limits at fixed $t$ pass in trace norm. Then $x(1+t x^*x)^{-1}\to x$ in trace norm by integrability. More explicitly, for the regularized outputs $x_\lambda$ after the final cutoff,
\[
 |\tau(W_u^*(x_\lambda-x_t)W_v)|
 \le\|W_v W_u^*\|\,\|x_\lambda-x_t\|_1,\qquad
 \|x-x_t\|_1=\tau\left(\frac{t|x|^3}{1+t|x|^2}\right)\downarrow0 .
\]
Each commutator entry uses a finite sum of these pairings. Vanishing of all sufficiently large finite minors survives these limits.

To recover the word matrix, fix $a$ and write a nonempty column word as $v=\bar a\, b^\vee$. For allowed $v$, the word $ba$ is reduced. Formula \eqref{p40:wick} gives
\[
 \langle x e_{ba},e_u\rangle
              =\sum_{u=u'd,\ ba=v'd}c_{u'(v')^\vee}.
\]
Indeed the common suffix $d$ is untouched, and the remaining parts are the created and removed letters. The identity is a finite polynomial pairing, hence valid on $L^1$. If $a$ is a semicircular index, subtracting $\langle R_a x e_b,e_u\rangle$ removes exactly the nonempty common suffixes. If $a$ is a Haar index and $u$ does not end in $a$, there are no such suffixes and the same subtraction vanishes. When $u$ does end in that Haar index the desired coefficient is zero by the reduction rule. Thus the columns with this first letter are a submatrix of $[x,R_a]$ after setting forbidden rows to zero. The empty column adds at most one to the rank.

Finally the span of the rows $(c_{uv})_v$ is finite dimensional. Appending a letter to the row prefix defines a linear map on this span since it just restricts the suffix variable. Therefore $c_w=\xi M_{w_1}\cdots M_{w_n}\eta$ for fixed finite matrices and vectors. The sum of squares at length $n$ is
\[
            (\xi\otimes\bar\xi)
                 \left(\sum_a M_a\otimes\overline{M_a}\right)^n
                                             (\eta\otimes\bar\eta),
\]
which proves rationality.
\end{proof}
\section{From word growth to a moment threshold}\label{p40:sec3}

Put $S_n(x)=\sum_{|w|\le n}|c_w|^2$. The exponent in the next inequality includes the cost of summing over lengths.

\begin{lemma}\label{p40:ball}
For $1\le p<2$ and $x\in L^p(\M)$,
\[
                              S_n(x)=o(n^{6/p-3}).
\]
\end{lemma}
\begin{proof}\pf{ball}
For a homogeneous polynomial $\sum_{|w|=l} a_w W_w$, terms in \eqref{p40:wick} with $|v|=j$ have combined norm at most $(\sum |a_w|^2)^{1/2}$. The ranges of the creations of any fixed length are orthogonal. Thus the operator factors through the scalar coefficient matrix $(a_{uv})$ tensored with the identity, with contractions on both sides. Bound its norm by its Hilbert--Schmidt norm. Sum first over $0\le j\le l$, then over $l\le n$ by Cauchy--Schwarz. This gives the word inequality
\[
                   \|P\|_\infty\le(n+1)^{3/2}\|P\|_2
                       \qquad(\deg P\le n).
\]
If $\|P\|_2=1$, interpolation gives $\|P\|_{p'}\le(n+1)^{3/p-3/2}$ with $1/p+1/p'=1$. By duality $S_n(x)^{1/2}\le(n+1)^{3/p-3/2}\|x\|_p$. For $x_M=x1_{[0,M]}(|x|)$ let $\gamma=3/p-3/2>0$. Then
\[
 \frac{S_n(x)^{1/2}}{(n+1)^\gamma}
 \le\frac{\|x_M\|_2}{(n+1)^\gamma}+\|x-x_M\|_p .
\]
First let $n\to\infty$, then $M\to\infty$.
\end{proof}

\begin{proposition}\label{p40:mass}
For an integrable scalar rational function either the word expansion converges exponentially in norm or $S_n(x)$ is comparable with $n^k$ for $k=1$ or $2$. In the latter case $x\notin L^{6/(k+3)}$.
\end{proposition}
\begin{proof}\pf{mass}
Let $F$ be the rational series in Lemma~\ref{p40:hankel}. Its coefficients are nonnegative and the radius is at least one by Lemma~\ref{p40:ball}. If $F$ stays bounded on $[0,1)$, the coefficients are summable. Then $F$ is bounded throughout the open disk and its rational continuation has no pole on the closed disk. The squared masses decay exponentially, so the homogeneous norm bound in Lemma~\ref{p40:ball} gives exponential convergence in norm. The limit equals $x$ since the pairings agree on the weak-star dense polynomial algebra and both define normal functionals.

Otherwise $F$ has a pole of positive integral order $k$ at one. All other poles on the unit circle have order at most $k$ since $|F(z)|\le F(|z|)$. Hence $F(z)/(1-z)$ has a unique highest order pole there, of order $k+1$. Partial fractions give $S_n(x)\sim c n^k$ with $c>0$. Lemma~\ref{p40:ball} forces
\[
 x\in L^p\ \Longrightarrow\ k<6/p-3.
\]
At $p=1$ this gives $k\in\{1,2\}$. Substitution of $p=6/(k+3)$ excludes the endpoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p40:threshold}]\pf{threshold}
Compression by coordinate projections takes a matrix in $L^{3/2}$ to entries in the same space. Proposition~\ref{p40:mass} rules out both positive growth orders for each entry by finite trace. The remaining conclusions follow from norm convergence. The reverse implications are immediate. For sharpness let $s$ be a standard semicircular variable. Its density $\sqrt{4-x^2}/(2\pi)$ makes $(2-s)^{-1}$ unbounded with all positive moments below $3/2$ finite.

For the group example let $A$ be adjacency on the $(q+1)$-regular tree from a free basis and its inverses, $q=2d-1$, $d\ge2$. The diagonal resolvent of a branch at $z$ outside the spectrum is $g=(z-qg)^{-1}$ by deleting one edge, with $zg\to1$ at infinity. The full value is $(z-(q+1)g)^{-1}$. At $z=2\sqrt q$ its denominator is $(q-1)/\sqrt q>0$, and $g=(z-\sqrt{z^2-4q})/(2q)$. Inverting the imaginary part gives density comparable with $\sqrt{2\sqrt q-x}$ just below the edge and no atom there. This proves the same sharpness for $(2\sqrt q-A)^{-1}$.
\end{proof}
\section{Algebraic traces and the singular exponents}\label{p40:sec4}

\begin{lemma}\label{p40:algebraic}
For every rational matrix $X$ the function
\[
                        t\longmapsto \TT((I+t X^*X)^{-1})
                               \qquad(t>0)
\]
is algebraic over $\C(t)$.
\end{lemma}
\begin{proof}\pf{algebraic}
Replace each generalized inverse by the bounded expression of Lemma~\ref{p40:hankel}. At positive regularizations the whole matrix inside the trace is a corner or a constant linear combination of entries of the inverse of a polynomial matrix $B$ invertible at these parameters. Here the coefficients are rational in the real parameters. Indeed a polynomial $P$ is the upper right block of the inverse of a unit triangular matrix with upper right block $-P$. Direct sums and upper triangular blocks give sums and products of corners. For inversion of $C A^{-1}D$ border $A$ by the column $D$ and row $-C$ with zero in the last corner, and use the Schur complement. Adjoints use the adjoint representation.

To keep all parameters, take the trace of any entry of
\[
                        (B^*B+uI)^{-1}B^*,\qquad u>0.
\]
For large $u$ expand in $1/u$. The trace selects returns to the empty word. Represent a monomial by a path of letter steps in order of application. At matrix indices use transitions from input to output. Give each term from $-B^*B/u$ its coefficient including the factor $1/u$ on its first edge and use private intermediate vertices. A constant term is an identity step. Use a separate initial layer for $B^*/u$ with paths into the main indices and no returns to that layer. Thus words in the expansion correspond to paths on a finite set of states, with entries of the step matrices recording their weights.

The word graph is a rooted tree. From a vertex with first letter $a$ the allowed children prepend any letter except $\bar a$ when $a$ is a Haar index. At the root all letters are allowed. A downward step labelled $b$ is reversed by a step labelled $\bar b$. A semicircular step can either prepend its index or remove that index. Write $M_b$ for the transition matrix of the label $b$ with starting state indexing a row, $M_0$ for identity steps, and $F_a$ for returns avoiding the parent at a vertex of type $a$. Splitting off the first excursion gives
\[
         F_a=I+M_0F_a+\sum_{b\ {\rm allowed}} M_b F_b M_{\bar b}F_a .
\]
Use all letters in the equation for the root. At $1/u=0$ the surviving edges are acyclic, hence strictly upper triangular after ordering states. Return matrices at zero are upper triangular. Each term in the derivative of the nonconstant right side has a strictly upper triangular left factor and an upper triangular right factor. Thus this derivative is nilpotent. The algebraic implicit function theorem gives algebraic returns near zero, including the desired entries from the initial layer to the main indices. The polynomial identity extends throughout the positive parameter domain by analyticity.

Clear denominators in the relation and divide out the largest common power of $u$. Taking $u\downarrow0$ gives a nonzero polynomial relation for the required scalar trace. For the remaining parameters, the successive limits exist in measure as before, and the final positive contraction passes to the limit in trace. Repeat the same division and specialization one parameter at a time. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p40:exponents}]\pf{exponents}
Lemma~\ref{p40:algebraic} gives an algebraic Cauchy transform for the finite spectral measure of $T^*T$, by setting $t=-1/z$ first for negative $z$. Outside a finite exceptional set its upper half-plane branch extends analytically from above across each real interval, so Stieltjes inversion gives an analytic density there. Any remaining singular part is supported on the finite exceptional set. Just to the right of zero the density either vanishes or has a convergent Puiseux expansion with leading term $a x^\beta$, $a>0$, $\beta$ rational and greater than $-1$ by integrability. Integrating up to $s^2$ gives \eqref{p40:power} with $\alpha=2(\beta+1)$. The atom at zero is excluded from this calculation.

If $\alpha>3/2$, integration against $s^{-3/2}$ at the origin gives $T^\dagger\in L^{3/2}$. Theorem~\ref{p40:threshold} makes this inverse bounded, which gives a gap, a contradiction. For tails apply the same result to $X^\dagger$ and use the identical nonzero singular distributions on the domain and range under polar decomposition, with the singular values reciprocated. For self-adjoint matrices shift by $\lambda$ and use faithfulness of the trace to exclude a punctured gap at a nonisolated point.
\end{proof}

In particular, a rational matrix in the Lorentz space $L^{3/2,q}$ for any finite $q>0$ is bounded. Indeed for an unbounded one the function $R\,\TT(1_{(R,\infty)}(|X|))^{2/3}$ stays bounded below at infinity. The endpoint examples are in weak $L^{3/2}$.

\section{Products at the two thresholds}\label{p40:sec5}

\begin{maintheorem}\label{p40:products}
Let $B_1,\ldots,B_k$ be free bounded injective rational operators with singular exponents $\alpha_j$ as in \eqref{p40:power}. Assume that the algebra of each factor is free from that of all the others together. The singular exponent $\alpha$ of $B_k\cdots B_1$ satisfies
\[
                    \frac2\alpha-1=\sum_{j=1}^k
                                  \left(\frac2{\alpha_j}-1\right).
\]
In particular $6/(k+3)$ occurs for every $k\ge1$ both for scalar free group polynomials and for scalar semicircular polynomials. There is an integrable rational function with $S_n=(n+1)(n+2)/2$ and moment threshold $6/5$.
\end{maintheorem}
\begin{proof}\pf{products}
For a positive bounded injective $A$ define $r_A(u)$ by
\[
                    \tau((1+r_A(u) A)^{-1})=1-u,\qquad 0<u<1 .
\]
The inverse exists and is analytic by strict negativity of the derivative in the scale. For free $A,B$ the usual multiplication rule for the $S$-transform is
\begin{equation}\label{p40:mult}
               r_{A^{1/2}BA^{1/2}}(u)=
                          \frac{1-u}{u} r_A(u) r_B(u).
\end{equation}
For a short proof put $c=1-u$, $s=r_A(u)$, $r=r_B(u)$ and $t=csr/u$. Write $P=(1+sA)^{-1}=c+X$, $Q=(1+rB)^{-1}=c+Y$. Then
\[
                P(1+tAB)Q=PQ+(c/u)(1-P)(1-Q)=c+XY/u.
\]
For small positive $u$ both centered variables are $O(u)$ in norm. Inverting by a series gives $\tau((1+tAB)^{-1})=c$, since $\tau(Q(XY)^jP)=0$ for $j\ge1$ by alternating centered products and $\tau(QP)=c^2$. Cyclicity and analytic continuation give \eqref{p40:mult} on the full interval.

Take $A=|B_j|^2$. With $\beta_j=\alpha_j/2<1$ the spectral mass below $x$ is asymptotic to $c_j x^{\beta_j}$. Integration by parts and substitution give
\[
          \tau((1+tA)^{-1})\sim c_j t^{-\beta_j}
                          \int_0^\infty \frac{y^{\beta_j}}{(1+y)^2}\,dy.
\]
Indeed the mass is globally bounded by a constant times $x^{\beta_j}$. Thus $r_A(1-\epsilon)$ is asymptotic to a positive constant times $\epsilon^{-1/\beta_j}$. The squared modulus of the product has the iterated law in \eqref{p40:mult}, by cyclically moving the first factor to the other side of its adjoint and using freeness at each step. The transform of the product therefore diverges with order $1+\sum_j(1/\beta_j-1)>1$. A gap would give order one. Apply Theorem~\ref{p40:exponents} to the product and compare orders. This proves the formula.

Use disjoint free copies of $2-s$ or $2\sqrt q-A$ from the proof of Theorem~\ref{p40:threshold}. In the semicircular case with $k=2$ put $x=(2-s_1)^{-1}(2-s_2)^{-1}$. Its tail exponent is $6/5$, hence $x\in L^1$. Each single inverse has coefficient one on every power word of its own index. Indeed with $s=2\cos\theta$ its coefficient at length $j$ is
\[
  \frac1\pi\int_0^\pi
       \frac{\sin((j+1)\theta)\sin\theta}{1-\cos\theta}\,d\theta=1
\]
by the finite cosine sum. Cut each inverse by its own bounded spectral truncation, using a projection on the left of $x$ and one on the right. These products converge to $x$ in trace norm by integrability. Before the limit the two expansions concatenate by freeness, first for polynomials and then by $L^2$ approximation of both factors and H\"older. Thus the words of nonzero coefficient are precisely $1^i2^j$, $i,j\ge0$, each with coefficient one. Counting gives the claimed $S_n$.
\end{proof}

\begin{corollary}\label{p40:cusp}
Every exponent
\[
              \frac{12}{6+2k+3l},\qquad k,l\ge0,\quad k+l>0,
\]
occurs for a scalar integral free group polynomial. In particular, inverses of such polynomials with $S_n$ of quadratic growth can have distinct moment thresholds $6/5$ and $12/11$.
\end{corollary}
\begin{proof}\pf{cusp}
Take $B=\sqrt m-\sum_{j=1}^m a_j$ for $m\ge2$ free generators. The self-adjoint matrix with off-diagonal blocks $B,B^*$ and zero diagonal acts on a bipartite tree. Contracting the matching of constant edges gives the Cayley tree. Each vertex has one edge of modulus $\sqrt m$ and $m$ of modulus one. For the resolvent at $it$, $t>0$, let $-ix,-iy$ be the diagonal entries on the branches which omit, respectively, the heavy edge and a light edge. These are purely imaginary by the bipartition, with $x,y>0$. Deleting the initial vertex gives
\[
 x=(t+my)^{-1},\qquad y=(t+mx+(m-1)y)^{-1},\qquad
 h=\tau\big(t(t^2+B^*B)^{-1}\big)=(t+mx+my)^{-1}.
\]
Thus $t=y(t+(m-1)y)(t+my)$, so $y\to0$, $t/y\to0$ and
$h\sim y\sim (t/(m(m-1)))^{1/3}$. This excludes an atom at zero and a gap. The integral estimate in Theorem~\ref{p40:products} with scale $t^{-2}$ gives $h\sim c t^{\alpha-1}$, hence $\alpha=4/3$.

Choose $m=4$ and take $C=6-A$ on the tree of degree ten. Both polynomials are integral. Apply Theorem~\ref{p40:products} to $k$ copies of $C$ and $l$ copies of $B$, all on disjoint sets of free generators. For $(k,l)=(2,0),(1,1)$ both individual inverses and the inverse of the product belong to $L^1$. Each individual inverse has linear squared word mass by Proposition~\ref{p40:mass}, since its threshold exceeds $6/5$. For the product $X Y$ of the inverses, truncate $X$ on the left by a spectral projection of $|X^*|$ and $Y$ on the right by one of $|Y|$. As in the previous proof, the coefficients concatenate. The split of each contributing word is unique because the alphabets are disjoint. Hence
\[
       S_{\lfloor n/2\rfloor}(X)S_{\lfloor n/2\rfloor}(Y)
           \le S_n(XY)\le S_n(X)S_n(Y).
\]
This proves quadratic growth in both cases.
\end{proof}

\begin{corollary}\label{p40:scalarann}
If $f$ is a nonzero scalar group polynomial in free Haar generators and $v$ is a further free Haar generator, the Brown support and the spectrum of $vf$ are the closed annulus with radii
\[
 r_+=\|f\|_2,\qquad r_-=(\tau(|f|^{-2}))^{-1/2}.
\]
The inner radius is positive exactly for $f$ invertible in the reduced group algebra.
\end{corollary}
\begin{proof}\pf{scalarann}
A finite inverse second moment excludes a kernel. Apply Theorem~\ref{p40:threshold} to the affiliated inverse. Conversely an invertible element has finite inverse second moment. The Brown support is the scalar annulus of Haagerup and Larsen \cite{b40-hl}. For $d$ the largest word length in $f$, the free group length inequality gives
\[
 \|f\|_2^n=\|(vf)^n\|_2\le\|(vf)^n\|
 \le (1+n(d+1))^{3/2}\|f\|_2^n.
\]
Indeed the occurrences of $v$ separate the successive words, including empty words. For $r_->0$, truncate the exponentially convergent expansion of $f^{-1}$ at length $n^2$, obtaining $g_n$. Then
\[
 \|(vf)^{-n}-(g_nv^{-1})^n\|\le n C^{n-1}O(e^{-c n^2}),
 \qquad \|(g_nv^{-1})^n\|\le (1+n(n^2+1))^{3/2}\|g_n\|_2^n .
\]
Taking $n$th roots gives the two spectral exclusions. The spectrum contains the Brown support.
\end{proof}

\begin{corollary}\label{p40:virt}
Theorems~\ref{p40:threshold} and \ref{p40:exponents}, apart from the specified word basis, hold for rational matrices over the group ring of a finitely generated virtually free group, with $\A$ its reduced group $C^*$-algebra. In any fixed finite generating set, bounded outputs admit polynomial approximants of degree $n$ with norm error $O(e^{-cn})$. All exponents of Corollary~\ref{p40:cusp} occur already over the integral group ring of the free group on two generators.
\end{corollary}
\begin{proof}\pf{virt}
Choose a free subgroup $H$ of finite index $d$ in $G$. In the decomposition by left cosets $g_jH$, each left translation has one nonzero entry per column, a translation by an element of $H$. Ordinary matrix trace times the subgroup trace on this representation is $d$ times the group trace, as one sees by testing the vectors at the coset representatives. This normal inclusion preserves spectral projections, hence extends to affiliated operators and preserves Moore--Penrose inversion. Apply the two theorems to the expanded matrix. For bounded $x$, let $x_j$ be the blocks in the column of the identity coset. Then $x=\sum_j g_j x_j$ by evaluation on the identity vector and faithfulness. Approximate the finitely many $x_j$ in norm over $H$. Conversion to the chosen generators increases lengths by at most a fixed factor and an additive constant.

Finally the elements $a^j b a^{-j}$ for distinct positive integers $j$ freely generate in the group on $a,b$. In a reduced product collect powers at each consecutive index. The surviving nonzero powers of $b$ are separated by nonzero powers of $a$. Substitution preserves the trace of every word and thus each singular distribution.
\end{proof}
\par\endgroup

\begingroup
\piece{II}{The largest exponents and the two critical factors}{34}
\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TT}{\mathcal T}
\newcommand{\E}{\mathbb E}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p34:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p34:#1}, \hyperref[p34:proof:#1]{proof on p.~\pageref*{p34:proof:#1}}}
\section{Gaps in the list of exponents}\label{p34:sec1}
Let $T$ be a rectangular matrix over the complex group ring of a virtually free group acting by left convolution. Use $\TT=\Tr\otimes\tau$ for ordinary matrix trace times the group trace. Count strictly positive singular values by
\[
                     N_T(s)=\TT(1_{(0,s]}(|T|)).
\]
When there is no gap at zero, $N_T(s)\sim c s^\alpha$ with $c>0$. The power $\alpha$ is the Novikov--Shubin exponent in the singular-value convention. The corresponding power for $T^*T$ is $\alpha/2$.

\begin{maintheorem}\label{p34:gap}
The three largest possible finite exponents are
\[
                     \frac32,\qquad\frac43,\qquad\frac65.
\]
Every $12/n$ with $n\ge8$ an integer occurs already for an integral scalar polynomial over the free group of rank two.
\end{maintheorem}

\setcounter{tocdepth}{1}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Subject& Result and proof\\\midrule
Classification & Theorem~\go{gap}.\\
Rectangular matrices & Strict expansion and a gap, Lemma~\go{bcut}.\\
A moment bound & Separation of the critical blocks, Proposition~\go{split}.\\
The local equation & A quadratic or cubic balance, Theorem~\go{critical}.\\
Rational expressions & Both tails, Corollary~\go{both}.\\
The interval above one & Reduction to a product of two inverses, Theorem~\go{pair}.\\
Integral examples & Products with additive $2/\alpha-1$, Proposition~\go{examples}.\\\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[->] (0,0)--(12.45,0) node[right] {$\alpha$};
\draw[black!42] (0,.15) -- (0,3.55);
\draw[MidnightBlue,line width=1pt,domain=1:1.57,samples=80] plot ({20*(\x-1)},{6/\x-3});
\draw[black!35] (0,2)--(4,2);
\draw[black!35] (0,1)--(10,1);
\foreach \x/\y/\lab in {0/3/1,4/2/{6/5},6.6667/1.5/{4/3},10/1/{3/2}}{
 \draw[densely dashed,black!55] (\x,0)--(\x,\y);
 \fill[BrickRed] (\x,\y) circle(2pt);
 \node[below] at (\x,0){$\lab$};}
\node[left] at (0,2){$2$};\node[left] at (0,1){$1$};
\node[MidnightBlue] at (2.9,3.15){$6/\alpha-3$};
\draw[<->,teal,thick] (4.08,2.53)--(9.95,2.53);
\node[above,teal] at (7,2.54){Only linear growth};
\node[align=center] at (6.66,.69){cubic};
\node at (10,.53){quadratic};
\end{tikzpicture}
\caption{The curve bounds the integer order of growth of squared Fourier mass. Between $6/5$ and $3/2$ a single critical layer suffices. The two surviving exponents come from the order of the first nonzero term of its local equation.}
\label{p34:growthfig}\end{figure}

For example, on disjoint sets of generators take
\[
 U=2-\sum_{i=1}^{4}u_i,\qquad V=6-\sum_{i=1}^{5}(v_i+v_i^{-1}).
\]
The exponents of $U,V,VV',UV$ are respectively $4/3,3/2,6/5,12/11$,
where $V'$ uses fresh letters. Proposition~\ref{p34:examples} explains the addition rule behind these values.

Sauer \cite{b40-sau} proves rationality for free groups. We recall the algebraicity argument where we use it. The square-root and cubic-root alternatives are familiar from the matrix Dyson equation with flat self-energy \cite{b34-aek}. Here the starting matrix can have an arbitrary kernel and its linearization can be reducible. Kargin \cite{b34-kar} determines the exponent at zero for full homogeneous Hermitian semicircular pencils by the lattice of tight subspaces. The constant term of the affine pencil is essential to the exponents above one studied here.

\section{Removing the kernel}\label{p34:sec2}
Bounded invertible changes on either side compare positive singular distributions up to a constant rescaling of $s$ by the subspace variational principle. Adding a boundedly invertible direct summand has no effect near zero. These observations apply also to integrability of the generalized inverse. Passage to a subgroup of finite index expresses the matrix over a free group by left cosets, preserving spectral distributions up to the index in ordinary trace. Only finitely many free generators are needed.

The identity
\[
 \begin{pmatrix}I&-BD^{-1}\\0&I\end{pmatrix}
 \begin{pmatrix}A&B\\ C&D\end{pmatrix}
 \begin{pmatrix}I&0\\-D^{-1}C&I\end{pmatrix}
 =\begin{pmatrix}A-BD^{-1}C&0\\0&D\end{pmatrix}
\]
allows us to replace a polynomial by a larger linear pencil with the same exponent.
A group polynomial matrix is a Schur complement of an affine pencil with auxiliary pivots invertible in the reduced algebra. To realize a product $BC$, use the off-diagonal blocks $B,-C$ and an identity pivot. For $u_i^{-1}$ use the pivot $u_i$ and off-diagonal blocks $I,-I$. Repeat using separate auxiliary coordinates, adding terms by taking the direct sum of pivots. Multiplication on the left by a fresh generator $v$ turns the constant and the remaining positive letters into the free basis $v,vu_i$. It therefore suffices to consider $T=\sum A_i u_i$.

For $p$ by $n$ matrices $A_i$ put $A(V)=\sum A_i V$ on column subspaces. Let $d$ be the maximum of $\dim V-\dim A(V)$. Supermodularity gives least and greatest maximizers $V_-,V_+$. Write $W_\pm=A(V_\pm)$. The induced tuple
\[
                          V_+/V_-\longrightarrow W_+/W_-
\]
is square and full, meaning $\dim A(V)\ge\dim V$ on the quotient. Equality defines tight subspaces. In this section a full square tuple is simple if only zero and the whole space are tight.
Take $e_i=1$ throughout for Haar letters. The same calculation allows free semicircular summands with $e_i=0$ in a homogeneous pencil. For the Hermitian dilation $H$ with upper right block $T$ and zero diagonal let $X,Y$ be the two partial trace diagonal blocks of $(tI-iH)^{-1}$, $t>0$. Schur complements on the rooted word tree give
\begin{align*}
 X^{-1}&=tI+\sum_i A_iY_i A_i^*,& Y^{-1}&=tI+\sum_i A_i^*X_i A_i,\\
 X_i^{-1}&=X^{-1}-e_i A_iY_i A_i^*,&
 Y_i^{-1}&=Y^{-1}-e_i A_i^*X_i A_i .
\end{align*}
A Haar edge forbids immediate return in the detached branch. A semicircle retains every child by the monic Chebyshev recurrence, with a separate parent term. The positive solutions are unique since two systems comparable within a factor $a>1$ in both orders improve that factor strictly on substitution by the term $tI$. Hence all are semialgebraic. Put
\[
 P_i=X^{1/2}A_iY_i A_i^*X^{1/2},\qquad Q_i=Y^{1/2}A_i^*X_i A_iY^{1/2}.
\]
Their sums are $I-tX,I-tY$.

\begin{lemma}\label{p34:bcut}
If $\dim A(V)>\dim V$ on every nonzero subspace, $T$ is bounded below even with arbitrary single Haar letters.
\end{lemma}
\begin{proof}\pf{bcut}
Put $C_i=Y^{1/2}A_i^*X_i^{1/2}$ and $D_i=X_i^{-1/2}X^{1/2}$. The branch equations give
\[
 CC^*=\sum_i Q_i=I-tY,\qquad D_i^*D_i=I-e_iP_i .
\]
For $e_i=1$, put $Z_i=X_i^{1/2}A_iY_i^{1/2}$. Then
\[
 D_iD_i^*=(I+Z_iZ_i^*)^{-1}
 =I-Z_i(I+Z_i^*Z_i)^{-1}Z_i^*=I-C_i^*C_i .
\]
For $e_i=0$ one has $D_i=I$ and $C_i^*C_i=P_i$. If $\sum A_i^*v_i=0$ and $w_i=X^{-1/2}v_i$, then $(D_iw_i)_i$ belongs to $\ker C$. Compress the projection inequality $P_{\ker C}\le I-C^*C$ at coordinate $i$ and conjugate by $D_i^{-1}$ to get
\[
 |\langle h,w_i\rangle|^2\le
 \langle h,(I-(1-e_i)P_i)h\rangle
          \sum_j\langle w_j,(I-e_jP_j)w_j\rangle .
\]
Write $a=\Tr X^{-1}$. If $t/a\to0$ along a sequence, pass to $W=\lim X^{-1}/a$ and limiting $P_i$. On $E=(\ker W)^\perp$ their compressions $H_i$ sum to the identity because $W^{1/2}(I-\sum P_i^{\rm lim})W^{1/2}=0$. Put $K=\ker W$, $J=\sum A_i^*K$, $r=\dim E>0$. Dividing the inequality by $a$ yields it on $E$ for $z_i=W^{1/2}v_i$ with $P_i$ replaced by $H_i$. More explicitly the limiting relation space is
\[
 \mathcal R=\ker\left(E^b\longrightarrow\C^n/J,\quad
 (z_i)\longmapsto\sum_i A_i^*(W|_E)^{-1/2}z_i+J\right).
\]
Each relation modulo $J$ lifts by adding vectors in $K$ to the $v_i$.
Consequently $\dim\mathcal R\ge br-n+\dim J$ for $b$ letters.
Put $F_i=(I-e_iH_i+\epsilon I)^{1/2}$ and let $\Pi$ project onto
$(\bigoplus_i F_i)\mathcal R$. Applying the limiting inequality to $F_i h$ gives
\begin{align*}
 \langle h,\Pi_{ii}h\rangle
 &=\sup_{0\ne z\in\mathcal R}
   \frac{|\langle F_i h,z_i\rangle|^2}{\sum_j\|F_jz_j\|^2}
 \le \langle h,F_i(I-(1-e_i)H_i)F_i h\rangle,\\
 br-n+\dim J&\le\Tr\Pi\le\sum_i\Tr(I-H_i)+O(\epsilon)
 =(b-1)r+O(\epsilon).
\end{align*}
For the zero relation space the compression is zero. Letting $\epsilon\downarrow0$
gives $\dim J^\perp\ge r>0$, whereas $A(J^\perp)\subset E$ has dimension at most $r$.
This contradicts strict expansion.

Thus $X^{-1}=O(t)$ and $X_i\ge X$. Omitting one Haar coefficient leaves $\sum_{j\ne i} A_j^*A_j$ positive definite by strict expansion on lines. Consequently $Y_i=O(t)$. The matrices $x_i=tX_i,y_i=Y_i/t$ are uniformly bounded and uniformly positive by both equations. Their limits exist by semialgebraicity. Put $c_{ij}=1-e_i\mathbf1_{i=j}$. The scaled equations are
\[
 x_i^{-1}=I+\sum_j c_{ij}A_jy_jA_j^*,\qquad
 y_i^{-1}=t^2I+\sum_j c_{ij}A_j^*x_jA_j.
\]
At $t=0$ a variation $-y_j\le\dot y_j\le y_j$ gives
\[
 - (x_i-x_i^2)\le\dot x_i
 =-x_i\Big(\sum_j c_{ij}A_j\dot y_jA_j^*\Big)x_i\le x_i-x_i^2 .
\]
Thus the row derivative has norm at most $\max_i\|I-x_i\|<1$ in the relative
norms $\max_i\|x_i^{-1/2}\dot x_i x_i^{-1/2}\|$ and their $y$ analogues.
The column derivative has norm at most one. Apply the analytic implicit function theorem to the composition. Hence $\Tr Y/t=\Tr_\tau(t^2+T^*T)^{-1}$ extends analytically in $t^2$ through zero. Stieltjes inversion gives the gap and excludes a kernel.
\end{proof}

Use bases adapted to the two maximizers. The last diagonal block is strictly expanding by maximality. The adjoint of the first is too. Indeed a nonzero $U\subset W_-$ with $\dim\sum A_{i,11}^*U\le\dim U$ gives a proper column subspace of $V_-$ mapping into $W_-\ominus U$ with defect at least $d$, contradicting minimality. The first block has a bounded right inverse and the last a bounded left inverse. Bounded invertible row and column operations thus separate the three blocks.

On a simple square block $\Tr X=\Tr Y=m(t)$. Necessarily $t/a\to0$ since $X\ge cI/t$ would give $Y=O(t)$ and contradict equality of traces. The preceding $W$ argument now forces $J^\perp$ to be the entire column space by simplicity. Thus $W$ is invertible and $X$ has bounded condition number by compactness. The dual argument applies to $Y$. Both are comparable to $m(t)I$, so $X^{-1}\ge\sum A_iY A_i^*$ bounds $m(t)$ above. This proves injectivity, dense range and $N_T(t)\le2t\Tr Y=O(t)$ on every simple block. Triangular assembly preserves injectivity and dense range on the full middle quotient. Only the first block contributes to the kernel, giving $d$.

In particular a direct sum of simple middle blocks has positive mass $O(t)$ below $t$.
An exponent below one therefore forces a nonsplit extension in the middle quotient.

For use below we recall why the asymptotic is a power. On the free tree the resolvent of a nearest-neighbour Hermitian matrix at $1/z$, divided by $z$, has branch matrices
\[
 F_i(z)=(I-zD-z^2\sum_{j\ne i}B_j F_{\bar j}(z)B_j^*)^{-1}
\]
with on-site term $D$, oriented edge matrices $B_j$ and reverse index $\bar j$. The missing parent is restored at the root. At zero the right side is constant, hence the algebraic implicit function theorem applies. For standard free semicircular letters use the full word tree and omit no child. For a polynomial of longer words, border the resolvent pencil by the same product and inverse pivots as above. A possibly nonselfadjoint affine pencil $L$ so obtained at an invertible parameter has inverse recovered from the dilation resolvent at zero. Use first a separate resolvent parameter for the dilation. Its algebraic relation has coefficients rational in the real and imaginary parts of the original parameter, by the same tree recursion. Clear denominators and divide out the common power of the extra parameter before setting it to zero. This gives algebraicity of the traced inverse, for example restricting the original parameter throughout to the positive imaginary axis and then continuing analytically. Off finitely many real points the upper branch of the algebraic Cauchy transform extends analytically, so Stieltjes inversion gives an analytic density there. Near zero on the positive side the density either vanishes or has a convergent Puiseux expansion with leading power greater than $-1$. Apply this to the Hermitian dilation. This proves the asserted alternative.

\section{The moment and the critical blocks}\label{p34:sec3}
Replace each Haar variable by $q(s)q(t)$ on separate free standard semicircles, where $q(x)=(1+i\sqrt2x)/(1-i\sqrt2x)$. The semicircle integral $h=\tau((1+a s^2)^{-1})$ satisfies $h+ah^2=1$. At $a=2$ this makes $\tau(q(s))=0$. The product is Haar by alternating centred factors. All pivots are boundedly invertible. Another Schur linearization therefore reduces the full square quotient to a square affine semicircular pencil $P=D-\sum B_i s_i$, injective with dense range. We write $\E$ for entrywise trace. Assume $P^{-1}\in L^{6/5}$.

\subsection{Normalization at zero}
For a Hermitian pencil $H=D_0-\sum C_i s_i$ let $G(z)=\E(H-zI)^{-1}$. The word tree gives
\begin{equation}\label{p34:dyson}
 G(z)^{-1}=D_0-zI-\sum_i C_iG(z)C_i .
\end{equation}
At a word $w=i_1\cdots i_l$ the Fourier coefficient of the resolvent is $G(z)C_{i_1}G(z)\cdots C_{i_l}G(z)$, by successive elimination along the root path. Use the standard word basis $W_w$ determined by $W_\varnothing=1$ and $s_i W_{jv}=W_{ijv}+\delta_{ij}W_v$, with $W_i=s_i$. Taking $z=it\to0$ for the Hermitian dilation with upper block $P$ gives convergence in $L^1$ by domination by $|H|^{-1}$. Thus $G(0)$ is invertible by \eqref{p34:dyson} in product form, and the bottom left block $M=\E P^{-1}$ is invertible. Replace $P$ by $PM$ so the new inverse has mean $I$. With $A_i=B_i M$ the equations become
\begin{equation}\label{p34:normal}
 P=I+\sum_i A_i^2-\sum_i A_i s_i,\qquad
 \E(W_w^*P^{-1})=A_{i_1}\cdots A_{i_l}=A_w.
\end{equation}

Put $\Phi(X)=\sum_i A_i X A_i^*$. For $1\le p<2$, the word mass of a scalar $x\in L^p$ satisfies
\[
 S_n(x)=\sum_{|w|\le n}|\tau(W_w^*x)|^2=o(n^{6/p-3}).
\]
Indeed on full Fock space $W_w=\sum_{w=uv} L_u L_{v^{\rm rev}}^*$ for the left creations $L_i$. For each split length the creation ranges are orthogonal, so the homogeneous sum has norm at most $(|w|+1)$ times its $L^2$ norm by the Hilbert--Schmidt bound on each coefficient matrix. Summing by Cauchy--Schwarz gives $\|Q\|_\infty\le(n+1)^{3/2}\|Q\|_2$ in degree at most $n$. For $1/p+1/p'=1$ and a bounded truncation $x_M$ this gives
\begin{align*}
 \|Q\|_{p'}&\le\|Q\|_2^{2/p'}\|Q\|_\infty^{1-2/p'}
 \le (n+1)^{3/p-3/2}\|Q\|_2,\\
 S_n(x)^{1/2}&=\sup_{\deg Q\le n,\ \|Q\|_2\le1}|\tau(Q^*x)|\\
 &\le\|x_M\|_2+(n+1)^{3/p-3/2}\|x-x_M\|_p.
\end{align*}
Divide by $(n+1)^{3/p-3/2}$, let $n\to\infty$, then $M\to\infty$.

Apply this entrywise at $p=6/5$. It gives $\sum_{j\le n}\Tr\Phi^j(I)=o(n^2)$. The series of the nonnegative coefficients $\Tr\Phi^j(I)$ is rational. It has at most a simple pole at one, since the partial sum bound implies growth $o((1-r)^{-2})$ at $r\uparrow1$ by Abel summation. In fact with $b_n=\sum_{j\le n}\Tr\Phi^j(I)$ and $|z|=r<1$,
\[
 |\Tr(I-z\Phi)^{-1}(I)|\le (1-r)\sum_{n\ge0}b_n r^n=o((1-r)^{-2}).
\]
This bounds every unit-circle pole, as in Figure~\ref{p34:growthfig}. Thus $\Tr\Phi^j(I)$ is bounded, and positivity gives power boundedness of $\Phi$.

\begin{proposition}\label{p34:split}
For \eqref{p34:normal} with $\Phi$ power bounded the tuple is block upper triangular with two outer diagonal tuples of spectral radius less than one for their completely positive maps, and a middle tuple which splits as a direct sum of irreducible tuples of spectral radius one. The outer pencils are boundedly invertible. The largest singular tail of the inverse is determined by the middle diagonal summands.
\end{proposition}
\begin{proof}\pf{split}
Take the Ces\`aro limit $R$ of $\Phi^j(I)$ and let $U$ be its range, invariant under all $A_i$ since $\Phi(R)=R$. The compression on the quotient has Ces\`aro limit zero on the identity. Its powers are bounded and it must have spectral radius below one. Indeed some iterate maps the identity to a positive matrix of norm below one by averaging traces. On $U$ conjugate the coefficients so that the map becomes unital. For its trace adjoint take the Ces\`aro limit on the identity, of range $V$. This is invariant for the adjoint coefficients, so $V^\perp$ within $U$ is invariant for the original ones. The restriction there is subcritical by the same trace argument applied to the adjoint. The compression to $V$ is unital and has a faithful invariant state. If a subspace is invariant its projection $Q$ satisfies $\Phi(Q)\le Q$ on this compression, hence equality by faithfulness. The complementary projection is fixed too, giving a reducing subspace. Iterate to obtain the asserted splitting.

For a subcritical diagonal the series $\sum A_w W_w$ converges in norm by the homogeneous estimate and exponential decay of $\Tr\Phi^j(I)$. For $Z=\sum A_w W_w$ the two terms of the recurrence give
\[
 \sum_i A_i s_i Z=(Z-I)+\sum_i A_i^2 Z,\qquad PZ=I.
\]
A right inverse in a finite matrix von Neumann algebra is two-sided. Bounded row and column operations eliminate the links involving the outer blocks. On the middle, \eqref{p34:normal} is block diagonal. Each diagonal inverse is its own block of the full inverse by triangularity in the affiliated algebra, with mean $I$ and the inherited moment bound.
\end{proof}

\section{The equation on one critical block}\label{p34:sec4}
Assume now that $A$ in \eqref{p34:normal} is irreducible and $\sum_i A_i A_i^*=I$. Write $\rho$ for the invariant state of $\Phi$. Its density is positive definite by irreducibility. It is unique since the fixed matrices of this unital map are scalars. Indeed the Schwarz inequality and faithfulness force equality for any fixed point, so it commutes with all the coefficients. We give the equality argument below.

\begin{maintheorem}\label{p34:critical}
Suppose that the pencil in \eqref{p34:normal} has integrable inverse of mean $I$, with the displayed Fourier coefficients. Its singular exponent is $3/2$ precisely when there is an invertible Hermitian $J$ with
\[
                JA_i=A_i^*J\quad\text{for all }i,\qquad \rho(J)\ne0 .
\]
In every other case it is $4/3$.
\end{maintheorem}

\begin{proof}\pf{critical}
The inverse is outside $L^2$ because the squared mass in each degree is $\Tr\Phi^j(I)=\Tr I$. The power law therefore has exponent $\alpha>1$ by integrability and $\alpha\le3/2$ by the word bound at $p=3/2$. In particular $1<\alpha<2$.

If a nonzero intertwiner $J$ exists take a nonzero Hermitian part after a scalar rotation. It is invertible by irreducibility and unique up to real scale among Hermitian solutions. Put $H=JP$ in this case. It is Hermitian with $C_i=JA_i$ and $U=\E H^{-1}=J^{-1}$. Otherwise take the Hermitian dilation of $P$, with $U$ the matrix interchanging its two halves and $C_i$ the dilation of $A_i$. In both cases put
\[
       \mathcal L(B)=\sum_i (UC_i)B(UC_i)^* .
\]
In the first case take $R=I$. In the second the matrices $UC_i$ are $\diag(A_i^*,A_i)$, so take $R=\diag(S,I)$ where $S>0$ is the density of $\rho$. We have $\mathcal L(R)=R$.

For $G(z)$ as in \eqref{p34:dyson} set
\[
 W=R^{-1/2}(G(z)-U)R^{-1/2},\quad D=R^{1/2}U^{-1}R^{1/2},
 \quad E=R^{-1/2}U^2R^{-1/2}.
\]
Then $D$ is Hermitian and $E>0$. With $\Delta=G-U$ subtract
\eqref{p34:dyson} at zero and multiply by $U$ on both sides to get
\[
 U-UG^{-1}U=\Delta(I+U^{-1}\Delta)^{-1}
 =z U^2+\sum_i UC_i\Delta C_iU .
\]
Conjugation by $R^{-1/2}$ gives
\begin{equation}\label{p34:exact}
 W(I+DW)^{-1}=\Psi(W)+zE,\qquad
 \Psi(B)=R^{-1/2}\mathcal L(R^{1/2} B R^{1/2})R^{-1/2}.
\end{equation}
Here $\Psi$ is unital completely positive. It has a faithful invariant state $\varphi$ obtained by combining the invariant states on its one or two irreducible diagonal blocks, with positive weights. Existence on each follows by Ces\`aro averaging on densities and faithfulness by irreducibility.

Write $\mathcal P$ for its Ces\`aro projection and $\mathcal Q=I-\mathcal P$ on matrices. To see the fixed space explicitly write $\Psi(B)=V_0^*(I\otimes B)V_0$ with $V_0$ the isometry stacking the adjoints of its coefficients. Equality in $\Psi(B^*B)\ge\Psi(B)^*\Psi(B)$ means $(I\otimes B)V_0=V_0\Psi(B)$. For a fixed point equality follows by applying $\varphi$, also to its adjoint. Thus the fixed algebra is the commutant of the coefficients and their adjoints. In the two-block case an off-diagonal intertwiner would conjugate $A_i$ to $A_i^*$ simultaneously, contrary to the choice of case. Consequently $\mathcal P$ takes the invariant scalar mean on each diagonal block and kills off-diagonal blocks. Its range consists of one scalar or two independent diagonal scalars. It commutes with left and right multiplication by these block scalars.

\subsection*{The reduced equation}
Set $W_0=\mathcal P W$. On $\mathcal Q$ the derivative $I-\Psi$ is invertible. Solve the $\mathcal Q$ part of \eqref{p34:exact} by the analytic implicit function theorem for $\mathcal QW$ as a function of $W_0,z$ at zero. In the remaining equation, with the left side minus the right side as convention, the linear term is $-z\mathcal P E$ and the quadratic term at $z=0$ is $-W_0(\mathcal P D)W_0$. This is nonzero precisely in the one-block case with $\rho(J)\ne0$.

Otherwise put $V=(I-\Psi)^{-1}_{\mathcal Q}D$. This is Hermitian. At $z=0$ the complementary solution begins
\[
              W=W_0+W_0 V W_0+O(\|W_0\|^3).
\]
Use the expansion $W-WDW+WDWDW+\cdots$ in \eqref{p34:exact}. In the scalar case $W_0=aI$, the cubic term is $-a^3\mathcal P B$, where
\[
             B=VD+DV-D^2=V^2-\Psi(V)^2.
\]
In the two-block case $D,V$ are off-diagonal. With $W_0=\diag(aI,bI)$ the cubic term on the two diagonal blocks is respectively $-a^2 b(\mathcal P B)_{11}$ and $-ab^2(\mathcal P B)_{22}$. Moreover
\[
                  \mathcal P B=\mathcal P\big(\Psi(V^2)-\Psi(V)^2\big)\ge0 .
\]

\subsection*{Why the cubic cannot vanish}
If $\mathcal P B=0$, faithfulness gives equality in the Schwarz inequality for $V$. The isometry calculation implies that $\Psi$ preserves products on the algebra generated by $V$ and the fixed block scalars. In detail, $(I\otimes V)V_0=V_0\Psi(V)$ and its adjoint imply
\[
 \Psi(XV)=\Psi(X)\Psi(V),\qquad \Psi(VX)=\Psi(V)\Psi(X)
\]
for every $X$. The same identities hold for fixed block scalars.
For every small $Z$ in this scalar algebra the matrix
\[
               W=(I-ZV)^{-1}Z
\]
solves \eqref{p34:exact} at $z=0$ because
\[
 W(I+DW)^{-1}
 =(I-ZV+ZD)^{-1}Z=(I-Z\Psi(V))^{-1}Z=\Psi(W).
\] Its projection $\mathcal P W$ has derivative the identity in $Z$ at zero. Thus the reduced equation vanishes identically at $z=0$. Write $\mathcal R(W_0,z)$ for the analytic reduced left side minus right side. Then
\[
 \mathcal R(W_0,0)\equiv0,\qquad
 \mathcal R(W_0,z)=z\big(-\mathcal P E+O(\|W_0\|+|z|)\big),\qquad \mathcal P E>0 .
\] This contradicts the branch $G(it)\to U$. Hence at least one cubic coefficient is strictly positive in modulus.

\subsection*{Returning to the mass}
Put $m=t^{\alpha-1}$. For $z=it$ we have $\|W\|=O(m)$ since the resolvent difference is bounded in trace norm by integrating $\min(1/|x|,t/x^2)$ against the law of $H$ up to a fixed factor. Indeed with $\nu$ the law of $|H|$ and $1<\alpha<2$,
\begin{align*}
 \int_0^t x^{-1}d\nu(x)+t\int_t^\infty x^{-2}d\nu(x)&=O(t^{\alpha-1}),\\
 \Tr\Im G(it)=\int_0^\infty\frac{t}{x^2+t^2}d\nu(x)
 &\ge(2t)^{-1}\nu([0,t])\asymp t^{\alpha-1}.
\end{align*} The exponent is unchanged by the invertible factor $J$. In the dilation case the two diagonal imaginary traces coincide by polar decomposition. Positivity and faithfulness on each finite block give $|a|\asymp m$ and, when present, $|b|\asymp m$. In a component with nonzero leading coefficient of degree $j=2$ or $3$, the remaining error is $O(m^{j+1}+tm+t^2)$. Hence $t\asymp m^j$, giving $\alpha=1+1/j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p34:gap}, upper restrictions]\pf{gap}
A finite exponent above $6/5$ gives the required $6/5$ moment. Proposition~\ref{p34:split} separates the critical blocks. If none occurs there is a gap. Otherwise the smallest of their exponents controls the sum, and Theorem~\ref{p34:critical} gives exactly the two alternatives. This reasoning also applies directly to square injective rational expressions in free semicircular and Haar variables presented using bounded inverses, by the same realization.
\end{proof}

\section{Rational expressions at both ends of the spectrum}\label{p34:sec5}
\begin{corollary}\label{p34:both}
Form rectangular matrices $T$ from free standard semicircular variables and Haar unitaries by rational operations, adjoints and Moore--Penrose inverses. Intermediate operators may be unbounded. At zero $N_T(s)$ has a gap or a power law. At infinity $T$ is bounded or $\TT(1_{[R,\infty)}(|T|))\sim cR^{-\beta}$ with $c>0$. For either finite exponent the only possibilities above $6/5$ are $4/3$ and $3/2$. In particular an unbounded $T$ in $L^{6/5}$ has exactly one of these two tail powers. These conclusions also hold over a virtually free group.
\end{corollary}
\begin{proof}\pf{both}
Use the Haar substitution preceding \eqref{p34:dyson}, and first pass to a free subgroup of finite index in the group case. All entries belong to the affiliated division closure of the semicircular algebra. This is a skew field \cite[\S4]{b40-miy}. For a rank factorization $T=BC$ over the field with $B$ of full column rank and $C$ of full row rank, the one-sided inverses imply injectivity of $B$ and dense range of $C$ in the affiliated sense. Hence
\[
             T^\dagger=C^*(CC^*)^{-1}(B^*B)^{-1}B^*
\]
by the four Moore--Penrose equations. The inverses belong to the matrix ring over the field by elimination, since a nontrivial algebraic null column would contradict affiliated invertibility. Rank zero gives zero. This proves the assertion about the entries through all intermediate operations.

First isolate zero by forming the column
\[
             S=\binom{T}{T^*T}(I+T^*T)^{-1},
             \qquad |S|=|T|(I+|T|^2)^{-1/2}.
\]
It is bounded, and the change of variable is increasing and tangent to the identity at zero. Now complete the Hermitian dilation by the two kernel projections:
\[
             H=\begin{pmatrix}
             I-SS^\dagger & S\\ S^*&I-S^\dagger S
             \end{pmatrix}.
\]
Writing $E=SS^\dagger$, $F=S^\dagger S$, the orthogonality
$(I-E)S=S(I-F)=0$ gives
\[
 H^2=(I-E+SS^*)\oplus(I-F+S^*S),\qquad
 N_S(s)=N_T\big(s/\sqrt{1-s^2}\big)\quad(0<s<1).
\]
The completion acts by the identity on the kernel of the dilation. Hence $H$ is bounded and injective and $N_H(s)=2N_S(s)$ for $0<s<1$. Every entry of $H$ is in the bounded part of the same field. By Miyagawa's theorem \cite[Theorem 1.2]{b40-miy} it is obtained by bounded inversions from semicircular polynomials. The Schur construction realizes $H$ with boundedly invertible pivots. Its resolvent has algebraic trace by the dilation and specialization argument in Section~II.2, so its positive singular law has the asserted alternative. The resulting square affine pencil is injective with dense range. Apply the moment argument and Theorem~\ref{p34:critical} to it, using comparison up to rescaling for the exponent. Finally $N_{T^\dagger}(1/R)$ is exactly the stated tail at infinity by polar decomposition.
\end{proof}

\section{The interval above one}\label{p34:sec6}
For any operator $T$ in Corollary~\ref{p34:both} with finite exponent $\alpha>1$ at zero, use the completion there and normalize the resulting affine pencil by \eqref{p34:normal}. One can instead use the direct rectangular reduction for group matrices. In either construction the inverse has finite first moment, which suffices for \eqref{p34:normal}. A critical pencil below means a normalized irreducible pencil with unital map and integrable inverse as in Theorem~\ref{p34:critical}.

\begin{maintheorem}\label{p34:pair}
The series $\sum_{j\ge0}\Tr\Phi^j(I)r^j$ has a pole at $1$ of order one or two. The order is two exactly for $1<\alpha\le6/5$. In that case there exist two critical pencils $P_1,P_2$ and a bounded rational matrix $F$ with bounded inversions such that
\[
               \TT\left(1_{[R,\infty)}
               \left(\left|P_1^{-1}F P_2^{-1}\right|\right)\right)
                  \sim c R^{-\alpha},\qquad c>0.
\]
The individual pencils have exponents $3/2$ or $4/3$. All three factors may depend on the same semicircular variables.
\end{maintheorem}
\begin{proof}\pf{pair}
The word bound at $p=1$ gives $o(n^3)$ for the cumulative coefficients. Thus the pole order is at most two by the Abel argument above. Order zero would make the series summable at one. By positivity and rationality it would then have radius larger than one and the inverse series would converge in norm. Order one gives power boundedness and hence one of the two larger exponents by Proposition~\ref{p34:split} and Theorem~\ref{p34:critical}, whose proofs on individual blocks only require integrability. Conversely an exponent above $6/5$ implies power boundedness.

In order two all unit-circle poles have order at most two by positivity, so $\Phi^n$ has norm $O(n)$. Indeed its norm is bounded by $\Tr\Phi^n(I)$ by complete positivity. The Jordan form gives the nonzero positive limit
\[
                 R_0=\lim_{n\to\infty}\frac{2}{n^2}
                                  \sum_{j<n}\Phi^j(I),\qquad
                 \Phi(R_0)=R_0 .
\]
Nonzero follows also from the strictly positive double-pole coefficient. The range of $R_0$ is invariant for the tuple and the restriction is similar to a unital tuple. On the quotient the same scaled sum is zero in the limit by compression. Its scalar series has at most a simple pole at one, hence its map too is power bounded.

Write the normalized pencil in this triangular decomposition. The two diagonal inverses are integrable and have the prescribed Fourier coefficients by compression of the triangular inverse. Indeed an injective square upper triangular matrix over a finite von Neumann algebra has invertible affiliated diagonal blocks, by injectivity of the first followed by elimination. The splitting argument of Proposition~\ref{p34:split} applies on both diagonals. After bounded invertible row and column operations each is a direct sum of critical pencils and boundedly invertible pencils. The off-diagonal block changes by left and right multiplication by bounded rational factors. Eliminate every link involving an invertible summand, using its bounded inverse. All operations are rational with bounded inversions since the subcritical pencils are invertible in the generated $C^*$-algebra.

The remaining inverse has the critical inverses on the diagonal. If $P',P''$ are the critical direct sums, then
\[
 \begin{pmatrix}P'&-F\\0&P''\end{pmatrix}^{-1}
 =\begin{pmatrix}(P')^{-1}&(P')^{-1}F(P'')^{-1}\\0&(P'')^{-1}\end{pmatrix}.
\]
For an inverse $Z$ partitioned into $l$ blocks $Z_j$ padded with zeros, put
$m_Z(R)=\TT 1_{(R,\infty)}(|Z|)$. Compression and the singular value inequality give
\[
 \max_j m_{Z_j}(R)\le m_Z(R)\le\sum_j m_{Z_j}(R/l).
\] Every block has the power alternative by Corollary~\ref{p34:both}. Since each diagonal exponent is larger than $6/5$, some product attains $\alpha$.
\end{proof}

Thus for a nonisolated spectral point $\lambda$ of a self-adjoint rational matrix the punctured mass within $s$ of $\lambda$ obeys the same restrictions, by applying the results to $T-\lambda I$. At an eigenvalue this describes the continuous mass after the atom is removed.

\section{The integral examples}\label{p34:sec7}
\begin{proposition}\label{p34:examples}
For injective bounded scalar operators $B_j$ from disjoint free group alphabets, having singular exponents $\alpha_j<2$ and belonging to their respective group rings, the product has exponent $\alpha$ given by
\[
                      \frac{2}{\alpha}-1=\sum_j\left(\frac{2}{\alpha_j}-1\right).
\]
\end{proposition}
\begin{proof}\pf{examples}
For positive bounded injective $A$ use $r_A(u)>0$ defined by $\tau((1+r_A(u) A)^{-1})=1-u$ for $0<u<1$. For free $A,B$ put $c=1-u$, $s=r_A(u)$, $r=r_B(u)$, $t=csr/u$. Write $P=(1+sA)^{-1}=c+X$, $Q=(1+rB)^{-1}=c+Y$. Then
\[
        P(1+tAB)Q=PQ+(c/u)(1-P)(1-Q)=c+XY/u.
\]
For small $u$ the centred variables have norm $O(u)$. Expand the inverse on the right. Alternating centred products give $\tau(Q(XY)^jP)=0$ for $j\ge1$, so $\tau((1+tAB)^{-1})=c$. Cyclicity and analytic continuation give $r_{A^{1/2}BA^{1/2}}(u)=t$ throughout. For $A=|B_j|^2$ integration by parts gives
\[
 \tau((1+tA)^{-1})\sim c_j t^{-\alpha_j/2}
           \int_0^\infty\frac{y^{\alpha_j/2}}{(1+y)^2}\,dy ,
 \qquad N_{B_j}(s)\sim c_j s^{\alpha_j}.
\]
The bound $N_{B_j}(s)\le C s^{\alpha_j}$ supplies domination since
$\alpha_j<2$. For a product $CB$ of two free factors use
\[
 \tau f(B^*C^*CB)=\tau f\big(|C|BB^*|C|\big).
\]
This follows first for powers by cycling the outside factor and then for
continuous functions by uniform approximation. The factors $C^*C,BB^*$ are
free, and $BB^*$ has the law of $B^*B$. Thus for $A=|B_1\cdots B_k|^2$,
\begin{align*}
 r_A(1-\epsilon)
 &=\left(\frac{\epsilon}{1-\epsilon}\right)^{k-1}
    \prod_{j=1}^k r_{|B_j|^2}(1-\epsilon)\\
 &\sim c'\epsilon^{-\beta},
 \qquad \beta=1+\sum_j(2/\alpha_j-1)>1.
\end{align*}
The product is injective. If its squared law had a gap or a power at zero
of exponent at least one, integration by parts would give
$\tau((1+tA)^{-1})=O(t^{-1}\log t)$. This contradicts
$\tau((1+tA)^{-1})\sim(c'/t)^{1/\beta}$. Algebraicity leaves a power
$\alpha/2<1$. The same integral gives $\alpha=2/\beta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p34:gap}, realization]

Take $B=\sqrt m-\sum_{j=1}^m a_j$ for $m\ge2$ free generators. The self-adjoint matrix with off-diagonal blocks $B,B^*$ and zero diagonal acts on a bipartite tree. Contracting the matching of constant edges gives the Cayley tree. Each vertex has one edge of modulus $\sqrt m$ and $m$ of modulus one. For the resolvent at $it$, $t>0$, let $-ix,-iy$ be the diagonal entries on the branches which omit, respectively, the heavy edge and a light edge. These are purely imaginary by the bipartition, with $x,y>0$. Deleting the initial vertex gives
\[
 x=(t+my)^{-1},\qquad y=(t+mx+(m-1)y)^{-1},\qquad
 h=\tau\big(t(t^2+B^*B)^{-1}\big)=(t+mx+my)^{-1}.
\]
Thus $t=y(t+(m-1)y)(t+my)$, so $y\to0$, $t/y\to0$ and
$h\sim y\sim (t/(m(m-1)))^{1/3}$. This excludes an atom at zero and a gap. Integration as in Proposition~\ref{p34:examples} yields $h\asymp t^{\alpha-1}$ and hence $\alpha=4/3$. Choose $m=4$.

For $A$ the adjacency operator of the tree of degree ten, the branch resolvent satisfies $g=(z-9g)^{-1}$ with $zg\to1$. The full value is $(z-10g)^{-1}$. More explicitly,
\[
 g(z)=\frac{z-\sqrt{z^2-36}}{18},\qquad
 -\frac1\pi\Im\frac{1}{x-10g(x+i0)}
 =\frac{5\sqrt{36-x^2}}{\pi(100-x^2)}\quad(-6<x<6).
\]
The denominator of the full resolvent tends to $6-10/3>0$ at $6$.
Hence $N_{6-A}(s)\sim c s^{3/2}$ with $c>0$.
For $k$ free copies of $6-A$ and $l$ of the first example, the proposition gives
\[
 2/\alpha-1=k/3+l/2,\qquad
 \alpha=12/(6+2k+3l).
\]
Every integer $n\ge8$ occurs since $n-6$ is a sum of twos and threes.
To work in rank two replace successive generators by $a^j b a^{-j}$.
In the image of a reduced syllable word the intermediate powers of $a$ have
exponents $j_{i+1}-j_i\ne0$, so the word is nontrivial. This preserves the
trace and all the singular distributions.
\end{proof}

\begin{research}\label{question-1}
Does the list $12/n$ exhaust all positive finite exponents of complex free group matrices?
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{III}{Critical inverse pairs and the boundary test}{unitIII}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\spc}{\operatorname{spec}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{III:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{III:#1}, \hyperref[III:proof:#1]{proof on p.~\pageref*{III:proof:#1}}}

\section{Critical pairs}
For a rectangular matrix $T$ over the complex group algebra of a finitely generated free group, use ordinary matrix trace times the group trace, denoted by $\Tr_\tau$. In the absence of a gap above zero write
\[
 N_T(s)=\Tr_\tau 1_{(0,s]}(|T|)\sim c s^\alpha,\qquad
 \Tr_\tau |T^\dagger|^p<\infty\ \Longleftrightarrow\ 0<p<\alpha
 \quad (p>0).
\]
Here $T^\dagger$ is the affiliated Moore--Penrose inverse. The power law follows from algebraicity of the Cauchy transform of $T^*T$ \cite{b40-sau}. Off finitely many branch points and poles, Stieltjes inversion gives an analytic density. Integrate its first nonzero Puiseux term from zero to $s^2$, excluding the kernel. The exponent for the squared singular values is $\alpha/2$.

Let $a$ range over the oriented letters of a fixed free basis and write $\bar a=a^{-1}$. For a tuple $A$ put
\[
       M_A=\sum_a A_a a,\quad S_A=I-M_A,\quad
       A^\vee_a=A_{\bar a}^*,\qquad \Phi_A(X)=\sum_a A_a X A_a^* .
\]
A critical tuple has $\rho(\Phi_A)=1$. Our tuples satisfy $A_a A_{\bar a}=0$. Equivalence means simultaneous similarity over $\C$ with the letters fixed. The pair $A,B$ in the theorem is separated by the condition
\begin{equation}\label{III:condition}
               A\not\sim B\quad\text{and}\quad A\not\sim B^\vee .
\end{equation}

\begin{maintheorem}\label{III:pair}
Suppose $T$ is a rectangular complex free group polynomial matrix with $1<\alpha\le6/5$. In the construction below some pair of irreducible critical tuples realizes $\alpha$ as the integrability threshold of
\[
                           Y=S_A^{-1} F S_B^{-1},
\]
where $F$ is bounded rational with exponentially decaying Fourier shell norms. If a pair realizing $\alpha$ satisfies \eqref{III:condition}, then
\[
                   \frac1\alpha=\frac1{\alpha_A}+
                                 \frac1{\alpha_B}-\frac12 ,
\]
where $\alpha_A,\alpha_B$ are the singular exponents of $S_A,S_B$. In particular $\alpha=6/5$ for two exponents $3/2$ and $\alpha=12/11$ for $3/2$ and $4/3$. Two exponents $4/3$ cannot occur in such a pair.
\end{maintheorem}

Similarity and adjunction preserve the exponent. Thus a pair with distinct exponents
automatically satisfies \eqref{III:condition}. For instance
\[
 \frac34+\frac23-\frac12=\frac{11}{12},
 \qquad
 \frac23+\frac23-\frac12=\frac56.
\]
The two products in Proposition~\ref{III:sharp} have these different exponents
even though all their even radial moments have the same pole orders.

\setcounter{tocdepth}{1}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule Subject & Conclusion and proof\\\midrule
Coupled inverses & Theorem~\go{pair}, reduction in Lemma~\go{layers}.\\
Two small singular spaces & Fourier coefficients in Lemma~\go{green}, trace bounds in Proposition~\go{traces}.\\
All exponents above $6/5$ & The gap and the two values, Theorem~\go{gap}.\\
Boundary & Classification above one, Theorem~\go{boundary}.\\
Critical blocks & The cubic equation and the unitary case, Proposition~\go{cube}.\\
All words & Three sequences of pole orders for integrable inverses, Theorem~\go{radial}.\\
Fourier coefficients & Rationality and a critical realization, Theorem~\go{converse}.\\
Sharpness & Scalar integral examples in a free group of rank two, Proposition~\go{sharp}.\\\bottomrule
\end{tabularx}\end{center}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\definecolor{sea}{HTML}{146F76}
\definecolor{fire}{HTML}{9F5016}
\foreach \x/\y/\n in {0/1/a,0/-1/b,5.5/-1/c,5.5/1/d}{
 \coordinate (\n) at (\x,\y);}
\coordinate (e) at (1.4,0);\coordinate (f) at (4.1,0);
\draw (a)--(e)--(b) (c)--(f)--(d);
\draw[sea,line width=2.2pt] (e)--(f);
\draw[dashed] (2.75,.86)--(2.75,-.86);
\foreach \n in {a,b,c,d,e,f} \fill (\n) circle (2.2pt);
\draw[->,sea,thick] (0,1.35)--node[above]{$P$}(5.5,1.35);
\draw[->,sea,thick] (5.5,-1.35)--node[below]{$P$}(0,-1.35);
\draw[->,fire,thick] (-.38,-1)--node[left]{$Q$}(-.38,1);
\draw[->,fire,thick] (5.88,1)--node[right]{$Q$}(5.88,-1);
\node[sea,above] at (1.96,0) {$1/p$};
\node at (10.68,1.46) {$P=s^2(s^2+S_A S_A^*)^{-1},\quad p=s^{\alpha_A}$};
\node at (10.68,.65) {$Q=t^2(t^2+S_B^* S_B)^{-1},\quad q=t^{\alpha_B}$};
\node at (10.68,-.36) {$K=P^{1/2}FQ^{1/2}$};
\node at (10.68,-1.30) {$\displaystyle\frac{\|K\|_4^4}{p^2q^2}\ \le\ C\left(\frac1p+\frac1q\right)$};
\end{tikzpicture}
\caption{A term of the fourth trace in Proposition~\ref{III:traces}, with the four $F,F^*$ paths contracted. The middle edge separates the ends of both $P$ paths. Separating both $Q$ paths would require a crossing partition. Only one of the two losses can occur in a tree.}\label{III:cuts}
\end{figure}
\section{The boundary test}
Let $u_i$ be the canonical free Haar unitaries. The outer boundary admits a test
involving only a finite completely positive map.
\begin{maintheorem}\label{III:boundary}
Let $A$ be any square matrix polynomial in the $u_i$ without adjoints and let $z$ lie on the boundary of the unbounded component of $\C\setminus\spc A$. Suppose $zI-A(0)$ is invertible. Then $T=zI-A$ is injective and
\[
                         \alpha>1\quad\Longrightarrow\quad\alpha=4/3.
\]
Realize $T$ by a linear pencil as follows. Write
\[
 T=D+C(I-\mathcal U L)^{-1}\mathcal U B,\qquad
           \mathcal U=\operatorname{diag}(u_i I_{E_i}),
\]
with $D=zI-A(0)$ and $L$ strictly triangular in a basis of vectors of individual types. One chain of positions for each monomial suffices, with identities immediately above its diagonal, input at the end and its coefficient at the beginning. For the type projections $e_i$ put
\[
        B_i=e_i(L-BD^{-1}C),\qquad X=\sum_i B_i u_i,\qquad
                  \Phi(H)=\sum_i B_i H B_i^* .
\]
At the indicated boundary the spectral radius of $\Phi$ is one. Let $k$ be the order at $s=1$ of the pole of
\[
                     \Tr (I-s\Phi)^{-1}(I).
\]
If $k\ge2$ then $\alpha\le4/(k+2)$. If $k=1$ take a simultaneous triangularization of the $B_i$ into irreducible tuples. Retain the diagonal tuples $b=(b_i)$ for which $\Phi_b$ has spectral radius one. For each retained tuple take a positive definite fixed matrix $R_b$ of $\Phi_b$. Then
\[
 \alpha=
 \begin{cases}
 1 &\text{if some retained tuple has } b_i R_b b_j^*=0\text{ for all }i\ne j,\\
 4/3 &\text{otherwise.}
 \end{cases}
\]
The test also applies to $I-X$ directly whenever the spectral radius of $\Phi$ is one.
\end{maintheorem}

\section{The radial determinant}
For $X$ as above,
\[
       \|X^n\|_2^2=\Tr\Phi^n(I),\qquad
             \|X^n\|\le C\sqrt{n+1}\,\|X^n\|_2 .
\]
Distinct positive words give the first identity and the second by the strong Haagerup inequality of Kemp and Speicher \cite[Theorem 1.3]{ks} applied entrywise. For any positive map on a fixed matrix space its norm is comparable to the trace of its value on the identity, by order on Hermitian inputs. Consequently the spectral radius of $X$ is $\sqrt{\rho(\Phi)}$. Its spectrum is rotationally invariant.

Assume $\rho(\Phi)=1$. The trace of the resolvent has a pole at one since the terms $\Tr\Phi^n(I)$ are nonnegative and bounded below by a positive constant. For $0<r<1$ write $Y_r=(I-rX)^{-1}$. Orthogonality gives
\[
             \|Y_r\|_2^2\asymp (1-r)^{-k},\qquad
             \|Y_r\|\le C(1-r)^{-(k+2)/2}.
\]
For the second bound sum the homogeneous estimates and apply Cauchy--Schwarz with weights $r^{n/2}$ on both factors.

Put $\ell(T)=\Tr_\tau\log|T|$. Rotation invariance of Brown measure, spectral radius one and the circle mean of the logarithm imply $\ell(I-rX)=0$ for $0\le r\le1$. In particular $T=I-X$ is injective, and its inverse $Y$ exists as an affiliated operator. For $h>0$ the function
\[
       f(\lambda)=\Tr_\tau\log\big((I-\lambda X)^*(I-\lambda X)+h^2I\big)
\]
is radial and subharmonic. Indeed for $M=I-\lambda X$ the mixed derivative is the trace of
\[
 (M^*M+h^2 I)^{-1}X^*\big(I-M(M^*M+h^2 I)^{-1}M^*\big)X
\]
and is nonnegative. Thus $f(r)\le f(1)$. Subtraction of twice the corresponding zero logarithm yields
\[
             \Tr_\tau\log(1+h^2|Y_r|^2)
             \le\Tr_\tau\log(1+h^2|Y|^2).
\]
One can see this directly on the singular measures by inversion. Integrate against $h^{-p-1}dh$ for $0<p<\min(2,\alpha)$ to obtain $\|Y_r\|_p^p\le\|Y\|_p^p$. Now $\|Y_r\|_2^2\le\|Y_r\|^{2-p}\|Y_r\|_p^p$ gives
\begin{equation}\label{III:upper}
                            \alpha\le4/(k+2).
\end{equation}
The logarithmic comparison works even for $p<1$.

\subsection{The power bounded case}\label{III:power}
The pole is simple precisely when $\Phi$ is power bounded. Indeed the positive resolvent series has norm comparable to its value on $I$ in trace. Every unit modulus eigenvalue has Jordan block size at most $k$, since the norm at $s$ of any argument is bounded by a constant times the trace series at $|s|$ by positivity of the powers. Conversely power boundedness gives a simple pole.

Take the Ces\`aro limits $Q,P$ of $\Phi^n(I),(\Phi^*)^n(I)$, respectively, where $\Phi^*$ is the trace adjoint. They are positive fixed matrices. Put $V=\operatorname{im}Q$ and $W=V\cap\ker P$. Both are invariant under every $B_i$. On the quotient by $V$ the induced positive map has radius less than one. Otherwise a nonzero positive fixed matrix for its adjoint lifts to one supported on $V^\perp$, contradicting the equality of its pairings with $I$ and $Q$. One can obtain a fixed matrix by Ces\`aro averaging the identity on the quotient, since the induced powers are bounded and their traces stay bounded below at radius one. The same proof on $\ker P$ using $P$ shows that the restriction to $W$ has radius less than one.

On $V/W$ there is a positive definite fixed matrix and one for the adjoint, by compression of $Q$ to the quotient and restriction of the form $P$ to $V$. Make the tuple unital by similarity using the square root of the first matrix. For every common invariant subspace with projection $E$, the unital map sends $E$ to a matrix at most $E$. Pairing with the faithful adjoint fixed matrix gives equality. The upper off-diagonal blocks vanish by unitality, so the tuple splits into irreducibles, each critical. This proves the asserted description of all critical composition factors by Jordan--H\"older. Since the two outer pencils are invertible by the spectral radius formula, bounded triangular operations remove them. Such operations change singular values by at most constant factors by the variational characterization using subspaces of prescribed trace dimension.
\section{The irreducible critical equation}
\begin{proposition}\label{III:cube}
Suppose the tuple $B_i$ of size $d$ is irreducible and $\rho(\Phi)=1$. For a positive definite matrix $R$ with $\Phi(R)=R$, if $B_i R B_j^*=0$ whenever $i\ne j$, then $X$ is similar by a constant matrix to a Haar unitary and $I-X$ has exponent one. In all other cases $I-X$ has exponent $4/3$.
\end{proposition}
\begin{proof}\pf{cube}
There are positive definite matrices $R,L$ with $\Phi R=R$ and $\Phi^*L=L$. For example normalize the positive resolvent applied to the identity by its trace as the parameter tends to one. Irreducibility forces the range of the limit to be full. Apply the same argument to the adjoint. The fixed spaces are one-dimensional by subtracting a maximal positive multiple of a fixed matrix from another one and using irreducibility. There is no generalized eigenvector at one by pairing with the other fixed matrix.

Put $D_i=L^{1/2} B_i R^{1/2}$. The two sums
\[
 \sum_i D_i^*D_i=R^{1/2}LR^{1/2},\qquad
 \sum_i D_iD_i^*=L^{1/2}RL^{1/2}
\]
have the same eigenvalues. Squaring and taking traces cancels the same-index terms and gives
\[
 \gamma=\sum_{i\ne j}\Tr D_i^*D_iD_j^*D_j
        =\sum_{i\ne j}\Tr D_iD_i^*D_jD_j^*\ge0 .
\]
Since $\Tr D_i^*D_iD_j^*D_j=\|D_iD_j^*\|_{\rm HS}^2$, vanishing is precisely the condition in the statement. Then $C_i=R^{-1/2}B_iR^{1/2}$ satisfy $\sum_i C_i C_i^*=I$ and $C_i C_j^*=0$ for distinct indices. Hence $\sum C_i u_i$ is a coisometry in a finite algebra, so unitary. All its nonzero moments vanish by positive words and adjunction, giving Haar law and exponent one. We henceforth have $\gamma>0$.

\subsection*{The two excluded edges}
Replace the identity term in $I-X$ by a fresh Haar unitary, and absorb the minus signs. The singular law is unchanged by multiplying on the left by the inverse of the fresh letter and using the free basis change. Write $B_0=I$ for this new coefficient. The Hermitian dilation has off-diagonal blocks $\sum_{i\ge0}B_i u_i$ and its adjoint. For $t>0$ let $M_i,N_i$ denote the two diagonal Green matrices at the root of the branches with edge $i$ deleted, using the resolvent $(tI-iH)^{-1}$ of the dilation $H$. The bipartite graph of the dilation is a forest, since a nonbacktracking path reads a reduced word. Schur complements at the root give
\[
 M_i^{-1}=tI+\sum_{j\ne i} B_j N_j B_j^*,\qquad
 N_i^{-1}=tI+\sum_{j\ne i} B_j^* M_j B_j .
\]
These equations have a unique positive solution. Indeed if two positive systems are comparable in both orders within a smallest factor greater than one, substitution improves it strictly because of $tI$.

Put $U=M_0^{-1},V=N_0^{-1}$ and set $t=h^3$, $U=h A$, $V=h B$, $M_i=h F_i$, $N_i=h G_i$ for $i>0$. The sums below use positive indices.
\begin{align*}
 A&=h^2I+\sum_i B_i G_i B_i^*,&
 B&=h^2I+\sum_i B_i^* F_i B_i,\\
 F_i&=\left[B^{-1}+h^4 I+h^2\sum_{j\ne i}B_jG_jB_j^*\right]^{-1},\\
 G_i&=\left[A^{-1}+h^4 I+h^2\sum_{j\ne i}B_j^*F_jB_j\right]^{-1}.
\end{align*}
At $h=0$ the solutions are $A=aR,B=bL,F_i=B,G_i=A$ for $a,b>0$. The last two equations solve analytically for $F_i,G_i$ near these points in $A,B,h^2$ since their right sides at zero are independent of $F_i,G_i$. Project the first two equations onto the complements of $R,L$ defined by pairing with $L,R$ respectively. The linearization on these complements at zero is $I-\Phi,I-\Phi^*$, invertible by the fixed-space calculation. Thus the complementary variables are analytic in $a,b,h^2$ and vanish at $h=0$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=Stealth,font=\small]
\node[circle,draw=MidnightBlue,inner sep=4pt] (l) at (0,0) {$A$};
\node[circle,draw=BrickRed,inner sep=4pt] (r) at (6,0) {$B$};
\foreach \s/\name in {1/i,-1/j}{
\node[draw=MidnightBlue,fill=MidnightBlue!4] (p\name) at (2,1.08*\s) {$G_{\name}$};
\node[draw=BrickRed,fill=BrickRed!4] (q\name) at (4,1.08*\s) {$F_{\name}$};
\draw[->] (p\name) -- (l);
\draw[->] (q\name) -- (r);
\draw[densely dotted,black!65] (p\name)--(q\name);}
\draw[<->,thick] (pi)--(qj);
\draw[<->,thick] (pj)--(qi);
\node[align=left] at (9,0) {Distinct indices\\contribute to $\gamma$.};
\end{tikzpicture}

\caption{The branch with incoming edge $i$ omits $j=i$. The two solid diagonals contribute $\|D_iD_j^*\|_{\rm HS}^2+\|D_jD_i^*\|_{\rm HS}^2$ to $\gamma$.}
\end{figure}
Pair the remaining two equations with $L,R$ and divide by $h^2$. The quotients extend analytically since the pairings annihilate the linear parts at $h=0$. For example
\[
           G_i=A-h^2 A\Big(\sum_{j\ne i}B_j^* B B_j\Big)A+O(h^4).
\]
At zero the two scalar equations are therefore
\[
                \gamma a^2 b=\Tr L,\qquad
                \gamma a b^2=\Tr R .
\]
They have a unique positive solution and Jacobian determinant $3\gamma^2a^2 b^2>0$. The implicit function theorem gives positive solutions for small positive $h$, hence the Green matrices by uniqueness.

For $T=I-X$ the full column Green trace is
\[
        \Tr_\tau t(t^2+T^*T)^{-1}
        =\Tr(V+U^{-1})^{-1}\sim a\,\Tr R\, t^{1/3}.
\]
The upper bound \eqref{III:upper} gives $\alpha<2$, so the power equivalent for $N_T$ gives a leading power $t^{\alpha-1}$ by substitution in the integral. Thus $\alpha=4/3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:boundary}]\pf{boundary}
Eliminate the lower and upper pivots respectively in
\[
 (T\oplus(I-\mathcal U L))\ \sim\
 \begin{pmatrix}D&C\\-\mathcal U B&I-\mathcal U L\end{pmatrix}
 \ \sim\ D\oplus(I-\mathcal U(L-BD^{-1}C)).
\]
Both equivalences use bounded invertible triangular factors. Thus they have the same gap test, injectivity and power exponent. Let the parameter vary, avoiding the finite spectrum of $A(0)$. Near infinity $\rho(\Phi)<1$ since the limiting strictly triangular products vanish beyond a fixed length. Throughout the unbounded component with finitely many points removed, continuity keeps $\rho(\Phi)<1$. Indeed reaching one would put one in $\spc X$ by rotational invariance. At the specified boundary point $\rho(\Phi)\le1$, and strict inequality would give invertibility. This proves criticality. Apply \eqref{III:upper} and the power bounded reduction. For $k=1$ the least exponent of the critical summands governs the direct sum, proving the test by Proposition~\ref{III:cube}.
\end{proof}
\section{Even radial moments for arbitrary words}
For a matrix $Z\in L^1$ write $\widehat Z(g)$ for its Fourier coefficient and
\[
                     Z_r=\sum_g r^{|g|}\widehat Z(g)g
\]
for radial damping in a fixed free basis. We call the coefficients recognizable if, extended by zero to unreduced strings, they are matrix coefficients of a finite-dimensional representation of the free monoid, entry by entry. The following result applies to any finite number of generators.
\begin{maintheorem}\label{III:radial}
Let $Z$ be unbounded, integrable and have recognizable Fourier coefficients. For each integer $q\ge1$ the function $\Tr_\tau|Z_r|^{2q}$ is rational in $r$ with pole order $d_q$ at one. Exactly one row of the following table applies for all $q$. The last column gives an excluded endpoint, so $Z\notin L^{p_*}$.
\[
\begin{array}{cccc}
\toprule
 (d_1,d_2)&d_q&\displaystyle\lim_{r\uparrow1}
       \frac{\log\|Z_r\|}{\log(1/(1-r))}&p_*\\
\midrule
 (1,4)&3q-2&3/2&4/3\\
 (1,5)&4q-3&2&3/2\\
 (2,7)&5q-3&5/2&6/5\\
\bottomrule
\end{array}
\]
Every unbounded integrable matrix rational over the free group algebra satisfies the hypotheses, allowing intermediate inversions in the affiliated algebra. In particular this applies to $Z=T^\dagger$ for every rectangular free group polynomial matrix without a gap above zero with $\alpha>1$, using the affiliated Moore--Penrose inverse. In this case $\alpha\le p_*$.
\end{maintheorem}

\begin{lemma}\label{III:recognition}
Every integrable matrix rational over the free group algebra has recognizable coefficients.
\end{lemma}
\begin{proof}\pf{recognition}
Write $Z=C T^{-1}D$ with polynomial matrices and $T$ invertible in the affiliated algebra. Such realizations follow by summing and multiplying block triangular realizations and by Schur complementation for inversion. Indeed for a product link the two diagonal pencils by $-D_1 C_2$ above the diagonal, and for an inverse take the top left inverse corner of $\left(\begin{smallmatrix}0&C\\-D&T\end{smallmatrix}\right)$. This also covers Moore--Penrose inversion, since the division closure for a free group is a skew field \cite{b40-lin}. For a rank factorization $A=EF$ over it with full inner ranks use $A^\dagger=F^*(FF^*)^{-1}(E^*E)^{-1}E^*$ for positive rank.

For $\epsilon>0$ set
\[
 Z(\epsilon)=(I+\epsilon ZZ^*)^{-1} Z,\qquad
 S=\begin{pmatrix}T&\epsilon DD^*\\-C^*C&T^*\end{pmatrix},
 \quad D'=\binom{D}{0},\quad C'=(C,0).
\]
Elimination in the affiliated algebra gives $S$ invertible there and $C'S^{-1}D'=Z(\epsilon)$. Indeed if $S(u,v)^t=(Df,0)^t$ in block notation, then $D^*v=Z^*Cu$ and $Cu=Z(f-\epsilon D^*v)$. The same Schur elimination for arbitrary right sides gives an affiliated inverse, since $I+\epsilon ZZ^*$ is invertible. The output $Z(\epsilon)$ is bounded and converges to $Z$ in $L^1$ by polar decomposition.

Consider the tree with edges given by left multiplication. A cone of words ending in one prescribed letter is separated by a single edge. Its indicator projection $P$ has finite-rank commutator with any fixed finite propagation matrix, since only a bounded neighbourhood of that edge contributes. Use the corresponding projections on rows and columns in rectangular expressions. We claim that $[P,Z(\epsilon)]$ has rank bounded independently of $\epsilon$, even though $S^{-1}$ may be unbounded. For $f$ in the dense domain of $S^{-1}D'$ put $y=S^{-1}D'f$. Then $S P y-D' P f$ belongs to the sum of the ranges of $[S,P]$ and $[P,D']$, of uniformly bounded dimension. Whenever this residual is zero, $D' P f$ belongs to the range of $S$ and $C' P y=Z(\epsilon) P f$ by injectivity and the bounded extension. Thus $C' P y-Z(\epsilon) P f$ factors linearly through the residual on this dense domain. Adding $[P,C']y$ gives the claimed rank bound by continuity of the commutator.

For two nonempty strings $v,w$ with reduced concatenation, $\widehat{Z(\epsilon)}(vw)$ is the entry from $w^{-1}$ to $v$. Partition rows by the last letter of $v$ and columns by the first letter of $w$. In each permitted block the two sites are on opposite sides of the indicated cut, so the block has bounded rank. Set the forbidden blocks to zero, discard unreduced strings and include the empty row and column. The resulting Hankel matrix has bounded rank, also in the entrywise limit by its minors. In particular for the matrix $H$ with $H_{v,w}=\widehat Z(vw)$ on reduced concatenations and zero elsewhere,
\[
 \operatorname{rank} H\le \dim(\text{empty row and column spaces})+
 \sum_{a\ne b^{-1}}\sup_{\epsilon>0}\operatorname{rank}[P_a,Z(\epsilon)]<\infty ,
\]
where $P_a$ cuts the last letter $a$. Appending a letter to the prefix acts linearly on these rows by prepending that letter to the argument. Starting at the empty row and evaluating at the empty suffix gives the required representation.
\end{proof}

\begin{lemma}\label{III:trees}
For recognizable Fourier coefficients of an integrable matrix, the squared shell norms $a_j=\sum_{|g|=j}\|\widehat Z(g)\|_{\rm HS}^2$ have rational generating function. The radial series converges in operator norm for $r<1$ and all the even trace moments are rational.
\end{lemma}
\begin{proof}\pf{trees}
We use the length estimate $\|\sum_{|g|=j} c_g g\|\le C(j+1)(\sum\|c_g\|_{\rm HS}^2)^{1/2}$. For scalar coefficients split convolution according to the number of cancelled letters. For fixed input length and cancellation count the output $ab$ groups products $c_{av} f(v^{-1}b)$ with fixed lengths of $a,b,v$. Cauchy--Schwarz over $v$ and summation over $a,b$ give the product of the two $\ell^2$ norms. Distinct input lengths give orthogonal outputs for that count. Sum over counts and then entries. By duality $a_j^{1/2}\le C(j+1)\|Z\|_1$. This gives norm convergence and at most polynomial growth. The shell generating function is rational by tensoring the coefficient representations with their conjugates and summing over letters at every step.

For the $2q$th moment expand the identity coefficient of $(Z_r^* Z_r)^q$ as closed walks specified by $2q$ successive group elements with product one. Use the tree of right multiplication and mark the partial products starting at the identity. Take their finite spanning tree, retain the marked vertices and branch vertices, and suppress all other vertices of degree two. There are finitely many rooted shapes for fixed $q$, including coincident marks. Distinguish the outgoing branches, for example by the least index of a mark below them. Each edge of a shape carries a nonempty reduced string oriented away from the root. Local distinctness of first outgoing letters at a vertex, including the reverse parent edge, is necessary and sufficient for an embedding, since the ambient graph is a tree.

Fix first and last letters on each edge. Every segment between successive marks traverses whole edges and reads their strings or their inverses. Expand the finitely many intermediate matrix indices at vertices. For an edge traversed $l$ times, its contribution sums products of $l$ representation entries for the same string, multiplied by $r^{l\,\mathrm{length}}$. Inverse strings are handled by transposition, reversing the endpoint indices and inverting each letter. The series is rational by tensor products and a finite last-letter state, or equivalently by a finite matrix geometric sum. The edges now sum independently. These identities hold initially at small $r$ by absolute convergence and then on the open unit interval by analytic continuation of the norm-convergent series.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{III:radial}]\pf{radial}
Damping is contractive in every $L^p$, $1\le p\le\infty$, and converges in $L^p$ for $p<\infty$ on that space. Indeed $r^{d(x,y)}$ on the tree is a Gram kernel, obtained by assigning to the two sides of each edge unit vectors of inner product $r$ and tensoring over separating cuts on finite subtrees. The corresponding Schur multiplier is unital completely positive, preserves trace on group matrices, and acts there by the specified Fourier factors. Use duality, interpolation and density.

Write $n=(1-r)^{-1}$ and $k=d_1$. If $Z$ were square integrable, the rational series for the nonnegative $a_j$ would converge at one and have radius greater than one. Indeed a nonnegative series of finite radius has a singularity at the positive endpoint, as is also seen by expanding at that endpoint using monotone convergence of the derivatives. Exponential decay and the length estimate would give boundedness. Thus $k$ is a positive integer. Cauchy--Schwarz gives
\[
    \|Z_r\|\le C\Big(\sum_j(j+1)^2 r^j\Big)^{1/2}
                \Big(\sum_j a_j r^j\Big)^{1/2}
        =O(n^{(k+3)/2}).
\]
All moments diverge by the $L^2$ divergence on a finite trace space. They have positive integral pole orders and positive leading constants. Write $m=d_2$. We have $m\le2k+3$ by the norm bound. Interpolation between $p$ and $4$ gives
\[
       \Tr_\tau |Z_r|^2\le
       (\Tr_\tau |Z_r|^p)^{2/(4-p)}
       (\Tr_\tau |Z_r|^4)^{(2-p)/(4-p)}.
\]
If $Z\in L^p$, $1\le p<2$, the power comparison is strict,
\[
                  k < m(2-p)/(4-p).
\]
For $\|Z-B\|_p<\eta$ with $B$ bounded, let
$c_j=\lim n^{-d_j}\Tr_\tau |Z_r|^{2j}$. The reverse triangle inequality for
$L^2,L^4$ preserves $c_1,c_2$ upon subtracting $B_r$. Equality of the powers would give
\[
 0<c_1\le \eta^{2p/(4-p)} c_2^{(2-p)/(4-p)}
 \quad\text{for all }\eta>0 .
\]
At $p=1$ we find $3k<m\le2k+3$. This gives exactly the three pairs in the table and excludes their endpoints $p_*=2(m-2k)/(m-k)$.

Log convexity makes the successive differences of the pole orders nondecreasing. They are integers bounded above by $k+3$ by the norm estimate. In the last two rows the first difference attains this bound. In the first row the only possible change would be a jump from three to four. Such a jump gives $\|Z_r\|^2\ge c n^4$ by a ratio of successive moments, while $d_2=4$. Truncate $Z_r$ at length $\lceil C_0 n\log n\rceil$ with $C_0$ large. The discarded part has norm $o(1)$ by the polynomial bound on the shells. For the truncation $A$ the length estimate summed up to twice that length yields
\[
           \|A\|^2=\|A^*A\|
           \le C(n\log n)^{3/2}\|A^*A\|_2
           =O((n\log n)^{3/2} n^2),
\]
a contradiction. This proves the sequences. The same argument applied to $(A^*A)^l$ gives the upper exponent $(3+d_{2l})/(4l)$ for the operator norm. Let $l$ tend to infinity and use the successive moment ratios for the reverse bound. Lemma~\ref{III:recognition} and integration of the positive singular tail give the final assertion.
\end{proof}
\section{Recognizable coefficients and rational operators}
For a coefficient function $c$ on strings let $\mathcal H(c)=(c(vw))_{v,w}$.
If $c(w)=C A_w D$, then
\[
 \mathcal H(c)=(C A_v)_v (A_wD)_w.
\]
In a minimal representation both factors have full internal rank. Thus finitely
many rows and columns recover every entry of each $A_s$ from the coefficients
$c(vsw)$. The $L^p$ assertion depends on taking these coefficients with the
zero convention at forbidden junctions.

\begin{maintheorem}\label{III:converse}
An integrable matrix over the free group von Neumann algebra is rational in the affiliated algebra if and only if its Fourier coefficients on reduced strings, extended by zero, are recognizable. In a minimal representation
\[
      \widehat Z(a_1\cdots a_j)=C A_{a_1}\cdots A_{a_j}D,\qquad
      M=\sum_{a} A_a\,a
\]
over the alphabet of generators and their inverses, one has
\[
      A_aA_{a^{-1}}=0,\qquad
      Z=C(I-M)^{-1}D,\qquad \rho(M)\le1 .
\]
For $1<p<\infty$,
\[
             Z\in L^p\quad\Longleftrightarrow\quad (I-M)^{-1}\in L^p .
\]
In particular every finite singular exponent greater than one for any rectangular free group polynomial matrix occurs for a square injective pencil $I-M$ of this form with $\rho(M)=1$.
\end{maintheorem}
\begin{proof}\pf{converse}
Take a finite representation of the coefficients. Restrict first to the span of the columns of $A_wD$ over all strings $w$ including the empty string, then divide by the common kernel of the $CA_v$. This gives minimality in the sense that these columns and rows span both spaces. Choose finitely many $v,w$ so that $R=(CA_v)_v$ stacked vertically and $B=(A_wD)_w$ stacked horizontally have a left inverse $R^-$ and a right inverse $B^-$, respectively. Thus with $\widehat Z$ extended by zero,
\[
 A_s=R^-\big[\widehat Z(vsw)\big]_{v,w}B^-,
 \qquad A_aA_{\bar a}=R^-\big[\widehat Z(va\bar a w)\big]_{v,w}B^-=0 .
\] At length $j$ the sum of squared norms of the $A_s$ is thus $O((j+1)^2)$ by the shell bound. The expansion of $M^j$ uses reduced strings of length $j$ alone. The length estimate gives $\|M^j\|=O((j+1)^2)$ and $\Tr_\tau M^j=0$ for $j>0$.

Consequently the Neumann series converges for $r<1$ and $C(I-rM)^{-1}D=Z_r$. Also $\ell(I-rM)=0$ by the logarithm series, and upper semicontinuity by truncating the logarithm gives $\ell(I-M)\ge0$. In particular $I-M$ is injective. Its inverse is the limit in measure of $(I-rM)^{-1}$. Indeed the spectral masses of $|I-rM|$ near zero tend uniformly to zero as $r\uparrow1$ and the cutoff shrinks, by norm convergence and injectivity. Continuous cutoff inverses then prove convergence in measure. Since $Z_r\to Z$ in $L^1$, this proves the representation and rationality. Lemma~\ref{III:recognition} gives the converse.

If $Z\in L^p$, every sequence $s\mapsto\widehat Z(vsw)$ on reduced strings with forbidden concatenations set equal to zero is the Fourier sequence of an $L^p$ element. For nonempty $s$ take $v^{-1}Zw^{-1}$ and delete the first and last letter cones giving cancellation with $v,w$ respectively. This uses boundedness of the first-letter projections of Mei and Ricard \cite[Theorem 4.1]{mr}, and adjunction for last letters. Adjust the empty coefficient separately. By the spanning argument the entries of $A_s$ are therefore Fourier sequences of an $L^p$ matrix. Its radial sums are $(I-rM)^{-1}$, so the measure limit gives the assertion. The reverse implication follows by taking the corner.

Finally use $Z=T^\dagger$ and the positive singular tail. An unbounded inverse corner forces $\rho(M)=1$ and the common integrability threshold above one is the common exponent. This also shows that $I-M$ is critical for its completely positive map since $\Tr_\tau (M^j)^*M^j=\Tr\Phi^j(I)$ and the length estimate loses only a polynomial factor.
\end{proof}
\section{Mixed orientations and the gap above six fifths}
\begin{maintheorem}\label{III:gap}
For every rectangular matrix over a complex free group algebra, the only finite singular exponents strictly greater than $6/5$ are
\[
                                  4/3,\qquad 3/2 .
\]
More precisely, for $\alpha>1$ the first pole order $d_1=1$ of the inverse forces one of these two values. The case $d_1=2$ forces $\alpha\le6/5$.
\end{maintheorem}

The same conclusion holds for virtually free groups by the trace preserving representation on cosets of a finite index free subgroup. We first explain why the distinction between the two pole orders leaves only irreducible systems in the first case.

Use Theorem~\ref{III:converse} on the Moore--Penrose inverse. The pole order of $\Tr(I-s\Phi)^{-1}(I)$ for the minimal realization equals $d_1$. Indeed each coefficient of $Z$ is a fixed corner of $A_w$ and each entry of $A_w$ is a combination of coefficients at strings with bounded prefix and suffix. Summing squares over length $j$ bounds each shell sum by a constant times a finite sum of shifted shell sums of the other. The two series are therefore comparable near one. For $d_1=1$ the power bounded reduction in Section~\ref{III:power} applies, since every restriction and quotient still satisfies $A_a A_{\bar a}=0$, where $\bar a=a^{-1}$. In particular the spectral radius formula still holds by the ordinary length estimate. The subcritical parts are invertible. On every irreducible critical summand the inverse of $I-M$ belongs to some $L^p$ with $p>1$, by the bounded elimination and Theorem~\ref{III:converse}.

\subsection{A quadratic form}
Work on one such summand. Normalize by similarity so that $\sum A_a A_a^*=I$. Fix $H>0$ with $\sum A_a^* H A_a=H$. Write
\[
            R_a=A_a A_a^*,\qquad
            \Psi(V)=\sum_a A_a V A_{\bar a},\qquad
            s_0=\sum_a\Tr(H R_a H R_a).
\]
Use the Hilbert--Schmidt inner product. The two maps $V\mapsto(A_a^*V)_a$ and $V\mapsto(V A_{\bar a})_a$ are isometries. Their cross product is $\Psi$, a contraction. In particular $\Psi(U)=U$ is equivalent to $A_a^* U=U A_{\bar a}$ for every $a$. Its fixed space is either zero or a line generated by an invertible Hermitian $U$, since adjunction preserves the space and the two tuples intertwined are irreducible. In the latter case take $H=U^2$, which is fixed by $\Phi^*$. The fixed space of the adjoint contraction is identical.

\begin{lemma}\label{III:strict}
Whenever $(I-\Psi)V=H$,
\[
              c=2\Re\Tr(H V)-\Tr H^2-s_0>0 .
\]
\end{lemma}
\begin{proof}\pf{strict}
Put $E_a=A_a^* V-V A_{\bar a}$, let $W(E)=\sum_a A_a E_a$, and put $C_a=A_a^* H A_a$. Then $W$ is a coisometry, $WE=H$ and
\[
        \|E\|_2^2=2\Re\Tr(H V),\qquad E_a A_a+A_a^* E_{\bar a}=0 .
\]
The last identity uses $A_a A_{\bar a}=A_{\bar a} A_a=0$. Hence $E$ is orthogonal to $Y_a=C_a A_a^*+A_{\bar a} C_{\bar a}$, with orthogonality understood in the direct sum. Moreover
\[
 WY=\sum R_a H R_a,\quad
 \langle H,WY\rangle=s_0,\quad
 \|Y\|_2^2=2\sum\Tr(H R_a H R_a^2).
\]
The two terms in $Y_a$ are orthogonal by the same forbidden product. With $P=I-W^*W$ we obtain
\begin{align*}
 s_0-\|P Y\|_2^2
  &=\sum_a\Tr\big(H(R_a-R_a^2)H(R_a-R_a^2)\big)\\
  &\quad+\sum_{a\ne b}\Tr(R_a H R_a R_b H R_b)\ \ge0.
\end{align*}
Both sums are nonnegative since $0\le R_a\le I$ and the last traces are pairings of positive matrices. Now $|\langle PE,PY\rangle|=s_0>0$, so $\|PE\|_2^2\ge s_0$. This is the desired weak inequality.

Equality forces all $R_a$ to be projections. Their sum is $I$, so they are orthogonal. We show that equality is incompatible with integrability of the inverse. Write
\[
      H_0=\sum R_a H R_a,\qquad K=V-H=\Psi(V).
\]
Equality in Cauchy--Schwarz gives $PE=-PY$, where $(PY)_a=A_{\bar a} C_{\bar a}=H_0 A_{\bar a}$ since the $R_a$ are orthogonal. Thus
\[
                 A_a^*K=(V-H_0)A_{\bar a}.
\]
Multiplying by $A_{\bar a}^*$ and summing gives $V-H_0=\Psi^*(K)$. Put $T_0=\sum A_a$, $Q=\sum A_a V R_{\bar a}$. Orthogonality of the final spaces and $A_aA_{\bar a}=0$ give
\[
       K=Q T_0,\qquad
       V-H_0=\sum A_a^* K A_{\bar a}^*=T_0^* Q,\qquad
       H=T_0^* H_0 T_0 .
\]
For the middle equality use $A_a^*A_b=0$ when $a\ne b$. Hence
$H-H_0=T_0^* Q-QT_0$. Taking the Hermitian part allows replacement of $Q$ here by its skew-Hermitian part. It still maps each $R_{\bar a}$ space to the $R_a$ space.

Write $\mathcal U=\sum R_a\,a$, so $M=\mathcal U T_0$, and put $W_0=\mathcal U Q=Q\mathcal U^*$. This is skew-adjoint. The last identity gives
\[
             M^*H_0 M-H_0=M^*W_0-W_0 M .
\]
Multiply on the left by $Z^*$ and on the right by $Z$ for $Z=(I-M)^{-1}$. Cancel the quadratic terms in the affiliated algebra before taking traces. Since $M Z=Z-I$, we get the integrable identity
\[
                 H_0-Z^*H_0-H_0Z=Z^* W_0-W_0 Z .
\]
Here $Z$ has constant Fourier coefficient $I$ and its coefficient at $a$ is $A_a$. Indeed the same assertions before taking the indicated diagonal summand hold by Theorem~\ref{III:converse}, and inversion of a triangular matrix with injective diagonal blocks preserves the inverse diagonal blocks. Alternatively use the radial inverse on this summand obtained by taking the same constant diagonal corner after triangularization. Thus the left trace is $-\Tr H_0$, while the right trace vanishes since $\Tr_\tau W_0 Z=\Tr Q T_0=0$ by $A_aR_{\bar a}=0$. This contradiction proves strictness.
\end{proof}
\subsection{Expansion at the inverse}\label{III:expansion}
Consider the tree operator
\[
                 I+i t J-\sum_a D_a\, a,\qquad D_aD_{\bar a}=0 ,
\]
where the constant matrix $J$ is invertible and $J^{-1}D_a$ or $D_a J^{-1}$ has the appropriate adjoint symmetry. In each application below multiplication on one side by a fixed invertible matrix gives a self-adjoint pencil plus $itI$. Hence the inverse and all detached branch inverses exist for $t>0$. Let $G$ denote the identity coefficient of the inverse. Write $G_a$ for the neighbour diagonal on the branch from the root through the edge with outward block $-D_a$, after removal of that edge. Schur complementation gives
\[
 G^{-1}=I+itJ-\sum_a H_a,\quad
 H_a=D_a G_a D_{\bar a},\quad G_a^{-1}=G^{-1}+H_{\bar a}.
\]
In our uses the inverse tends in $L^1$ to the inverse at zero with identity coefficient $I$ and neighbour coefficients $D_a$. This follows by dominated convergence on the self-adjoint pencil after the fixed multiplication, since its inverse at zero is integrable. The neighbour-to-root block of the inverse is $G_a D_{\bar a}G$, so $G\to I$, $H_a\to0$ and $G_a\to I$.

Put $\Delta=G-I$ and $\mathcal T(F)=\sum D_a F D_{\bar a}$. Then
\begin{align}
 (I-\mathcal T)\Delta
    &=-itJ+\Delta^2-\Delta^3 \notag\\
    &\quad-\sum_a D_a\Delta D_{\bar a}\Delta D_a\Delta D_{\bar a}
               +O(\|\Delta\|^4). \label{III:local}
\end{align}
Indeed $H_a=D_a\Delta D_{\bar a}-D_a\Delta D_{\bar a}G_{\bar a}H_a$ by the resolvent identity. In particular $H_a=O(\|\Delta\|)$. In the last product the identity part of $G_{\bar a}$ vanishes since $D_{\bar a}D_a=0$. The first correction is $\Delta-H_a$ and its $H_a$ part vanishes for the same reason. This gives the cubic term after expanding $G^{-1}$. All remainders refer to fixed finite matrices.

\subsection{A Hermitian intertwiner}
Suppose $\Psi(U)=U$ for invertible Hermitian $U$. Then $U(I-M)$ is self-adjoint. Use $D_a=A_a$, $J=U^{-1}$, multiplying on the left by $U$. Put $\Delta=xU+F$ with $F$ orthogonal to $U$. On the orthogonal complement $I-\Psi$ is invertible, so \eqref{III:local} gives $F=O(t+|x|^2)$. Pairing with $U$ gives
\[
                 0=-it\,d+x^2\Tr U^3+O(t|x|+t^2+|x|^3)
\]
for size $d$. If $\Tr U^3\ne0$, then $|x|\asymp t^{1/2}$ and $x^2/t\to id/\Tr U^3$. In particular $|\Im x|\asymp t^{1/2}$.

If $\Tr U^3=0$, let $V$ solve $(I-\Psi)V=U^2=H$ orthogonally to the fixed line. It is Hermitian by uniqueness. The complementary equation gives $F=x^2 V+O(t+|x|^3)$. Inserting this in the pairing gives
\[
                   0=-it\,d+c x^3+O(t|x|+t^2+|x|^4),
\]
where $c$ is that of Lemma~\ref{III:strict}, since $A_a U A_{\bar a}=R_a U$. Thus $|x|\asymp t^{1/3}$ and $x^3/t\to id/c$. Every cube root here has nonzero imaginary part. In both cases these comparisons follow first by absorbing the higher powers to bound $|x|^j$ by a multiple of $t$, then dividing by $t$.

The trace of the self-adjoint resolvent is $\Tr G U^{-1}$ and its imaginary part has magnitude comparable to $|\Im x|$. Its exponent is the singular exponent minus one, by the power equivalent and the upper bound $3/2$ of Theorem~\ref{III:radial}. Fixed invertible multiplication preserves this exponent. Thus the nonzero cubic trace gives $3/2$ and the zero cubic trace gives $4/3$.

\subsection{No intertwiner}
Use
\[
 D_a=\operatorname{diag}(A_a,A_{\bar a}^*),\qquad
                    J=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\]
Multiplication on the left by $J$ gives the self-adjoint dilation plus $itI$. The two diagonal maps of $\mathcal T$ are $\Psi,\Psi^*$ and the upper and lower off-diagonal maps are $\Phi,\Phi^*$ respectively. Thus the fixed directions occur only off the diagonal. Write the component of $\Delta$ along them as
\[
                B=-i\begin{pmatrix}0&x I\\yH&0\end{pmatrix}
\]
using the projections by pairing with $H$ and $I$, respectively. Here $x,y>0$ are comparable to each other and to $t^{\alpha_0-1}$, where $\alpha_0$ is the singular exponent of this summand. Indeed the two off-diagonal blocks of $G$ are $-i$ times positive matrices whose traces are both the singular integral of $t/(t^2+s^2)$ by the dilation formula. Pairing with the faithful $H$ preserves comparability. We have $1<\alpha_0\le3/2$ by integrability for some $p>1$ and Theorem~\ref{III:radial}.

Write $r=x+y$. The complementary part is $O(t+r^2)$ by \eqref{III:local}, since the complementary linear operator is invertible. In particular for $V=(I-\Psi)^{-1}H$ we have
\[
                  \Delta=B-xy\operatorname{diag}(V,V^*)+O(t+r^3).
\]
Pair the upper right equation with $H$. The two products from $\Delta^2$ contribute $i x^2 y\,2\Re\Tr(HV)$, the term $-\Delta^3$ contributes $-i x^2y\Tr H^2$, and the excluded edges give $-i x^2y\,s_0$. Therefore
\[
                 0=-it\Tr H+i c x^2 y+O(tr+t^2+r^4).
\]
By strictness and comparability $r^3\asymp t$, giving $\alpha_0=4/3$.

\begin{proof}[Proof of Theorem~\ref{III:gap}]\pf{gap}
Theorem~\ref{III:radial} excludes $d_1=2$ above $6/5$. For $d_1=1$ the reduction at the beginning of this section makes the exponent the minimum of the irreducible critical exponents just calculated. The same argument applies to an unbounded rational $Z$ in some $L^p$, $p>1$, by applying Theorem~\ref{III:converse} directly to $Z$. Its threshold equals the positive singular exponent of $I-M$ in a minimal realization. Proposition~\ref{III:sharp} realizes both values and the lower endpoint.
\end{proof}
\section{Sharpness of the pole bounds}
\begin{proposition}\label{III:sharp}
All three endpoints in Theorem~\ref{III:radial} are attained as singular exponents by scalar integral group polynomials on two free generators. The pair $(2,7)$ occurs both at $6/5$ and at $12/11$.
\end{proposition}
\begin{proof}\pf{sharp}
First work on disjoint free letters. Use the two factors
\[
        A=2-\sum_{i=1}^4 u_i,\qquad
        B=6-\sum_{i=1}^5(v_i+v_i^{-1}).
\]
Proposition~\ref{III:cube} gives $4/3$ for $A$. The Fourier coefficients of $A^{-1}$ on positive words of length $j$ are $2^{-j-1}$ and vanish elsewhere. Indeed for $X=\sum u_i/2$ the analytic sums $(1-rX)^{-1}$ converge in measure to $(1-X)^{-1}$ and are bounded in some $L^p$ with $p>1$ by the radial determinant estimate. They converge in $L^1$ by truncation, giving the coefficients. The squared shell sums are constant and the strong length inequality gives $\|(A^{-1})_r\|=O((1-r)^{-3/2})$. Thus its pole pair is $(1,4)$.

For the adjacency operator of the ten-regular tree the diagonal branch resolvent at $z>6$ is $h=(z-\sqrt{z^2-36})/18$, since $h=(z-9h)^{-1}$ and $h\sim1/z$. The full diagonal is $(z-10h)^{-1}$ and the coefficient at distance $j$ equals $h^j/(z-10h)$ by recursion. Inversion of the diagonal transform gives a positive square-root density at the right edge in the sense of a positive coefficient times $\sqrt{6-x}$, and no atom there. Hence $B$ has exponent $3/2$ and $B^{-1}$ has coefficients $(3/8)3^{-j}$ by monotone convergence of the resolvent in $L^1$. The shell sums of squares are constant for $j>0$ and the pair is $(1,5)$ by the endpoint bound.

For free factors of exponents $\alpha_1,\alpha_2<2$ without kernels the product has exponent
\[
                  \frac1{\alpha}=\frac1{\alpha_1}+
                            \frac1{\alpha_2}-\frac12 .
\]
Indeed its squared singular law is the free multiplicative convolution of the squared singular laws by polar decomposition and traciality. For a squared law $\nu$ let $\delta(t)=\int t/(t+x)\,d\nu(x)$. At exponent $\alpha_i<2$ this is asymptotic to a positive constant times $t^{\alpha_i/2}$. The defining formula for the $S$-transform gives
\[
                  S_\nu(-1+\delta)=\frac{\delta}{(1-\delta)t}.
\]
Multiplication of the transforms on $(-1,0)$ \cite{voi}, by real analytic continuation from zero, gives the displayed reciprocal rule by inversion. For the product, existence of a power equivalent follows from algebraicity, and the computed power of $\delta(t)$ is less than one, excluding a gap and exponents at least two. For the corresponding free convolution powers of the inverse laws see also \cite[Theorem 1.3]{kz}.

Take two independent free copies of $B$, or one $B$ and one $A$. This gives $6/5$ and $12/11$ respectively. The inverse product is integrable in both cases. Its Fourier coefficients are the products of the two inverse coefficient lists on concatenated words in the respective order. For justification, truncate the first inverse by a left spectral cutoff and the second by a right spectral cutoff. Their bounded product converges in $L^1$ by integrability of the product and strong convergence of the two cutoff projections. For the bounded factors the formula follows by $L^2$ approximation and disjoint alphabets. The second moment series thus has pole order two, so the pair is $(2,7)$.

Finally use distinct conjugates $b^i a b^{-i}$ in the group freely generated by $a,b$. Reduced words of length $j$ in these conjugates have ambient length between $j$ and $Cj$ by combining consecutive powers of $b$. Thus the embedding preserves the law and the second moment order by comparison. For the positive series of $A^{-1}$ group the damped terms by length in the conjugates. At length $j$ their $L^2$ norm is at most $r^j/2$, so the strong length estimate still gives the same operator norm bound. This proves all the assertions in rank two.
\end{proof}

In particular, $a$ free copies of the first factor and $b$ of the second give $\alpha=12/(6+3a+2b)$ for nonnegative integers $a,b$ with $a+b>0$. This recovers every $12/n$ for integers $n\ge8$. The entire sequence of even pole orders cannot distinguish all these exponents, already for integrable inverses.

\begin{research}\label{question-2}
Can two free rational matrices have different integrability thresholds and identical complete principal parts at the boundary for every even radial moment? Equality of the pole orders alone leaves $6/5$ and $12/11$ indistinguishable.
\end{research}

\section{The two critical summands}
\begin{lemma}\label{III:layers}
The pairs required in Theorem~\ref{III:pair} can be obtained from one invariant subspace of the minimal Fourier realization and the power bounded reduction on each of its two layers. For a pair attaining $\alpha$ the radial second moment of $Y$ has pole order two.
\end{lemma}
\begin{proof}\pf{layers}
By Theorem~\ref{III:converse}, $T^\dagger$ is a constant corner of $Z=(I-M_D)^{-1}$ with the same integrability range for $p>1$. The Fourier coefficients of $Z$ are the reduced products of the $D_a$. The positive map $\Phi=\Phi_D$ has radius one and, since $1<\alpha\le6/5$, its resolvent has pole order two at one by Theorems~\ref{III:gap} and \ref{III:radial}. The limit
\[
                P=\lim_{s\uparrow1}(1-s)^2(I-s\Phi^*)^{-1}(I)
\]
is nonzero, positive and fixed by $\Phi^*$. Its kernel is invariant for the $D_a$. On the quotient the induced adjoint has the faithful fixed form $P$, hence is power bounded by order comparison. On the kernel the trace resolvent of the restricted map has pole order at most one, by compressing the displayed identity to the kernel. Indeed if $E$ projects onto the kernel and $\Phi_0$ denotes the restriction, invariance gives
\[
 \Tr(I-s\Phi_0)^{-1}(I_0)=
 \Tr E(I-s\Phi^*)^{-1}(I)E=o((1-s)^{-2}).
\]
Rationality and Section~\ref{III:power} give power boundedness.

Order the kernel before the quotient. On each layer take the invariant flag from Section~\ref{III:power}. In suitable constant bases the tuple is upper triangular with subcritical outer diagonal blocks and a middle direct sum of irreducible critical tuples. Either outer block may be absent. All subcritical blocks have bounded inverses of their pencils, with exponentially decaying shell norms by the spectral radius formula. Thus on each layer the inverse has the integrability of its worst critical diagonal inverse, with exponent $4/3$ or $3/2$ if one is present.

Take the off-diagonal block of $Z$ from the second layer to the first. For each critical row $A$ in the first layer and critical column $B$ in the second, its corresponding corner is $Y=S_A^{-1}F S_B^{-1}$ by triangular inversion. Order $A$ last and $B$ first in their respective critical direct sums. If $J$ denotes the intervening subquotient and $M_{UV}$ the $(U,V)$ block of $M_D$, then
\[
 F(r)=rM_{AB}+r^2 M_{AJ}(I-rM_{JJ})^{-1}M_{JB},\qquad F=F(1).
\]
Both diagonal parts of $J$ are subcritical, so $F$ is bounded. The same formulas with each letter multiplied by $r$ give
\[
               Y_r=(I-rM_A)^{-1}F(r)(I-rM_B)^{-1},
                  \qquad F(1)=F .
\]
Here $Y_r$ is Fourier damping since all products with immediate cancellations vanish in the full realization. The factors $F(r)$ are fixed corners and products of subcritical inverses and finite letter matrices, analytic in $r$ near one.

Every other corner is a sum of bounded multiples of these corners and terms with at most one critical inverse. Indeed group each increasing path by its first and last critical index. Within one layer no path goes from one critical index to another, since the critical part is a direct sum between the two outer blocks. The threshold of the full inverse is thus attained by at least one such $Y$. Its radial second pole must be two. To see this, $Y$ is rational and integrable. A simple second-moment pole would give a power bounded minimal realization and threshold $4/3$ or $3/2$ by Theorem~\ref{III:gap} and its proof, a contradiction.
\end{proof}
\section{Fourier coefficients near the singular projections}
\begin{lemma}\label{III:green}
For a critical irreducible summand $A$ normalize by similarity so that $\Phi_A(I)=I$, and let $H_A>0$ satisfy $\Phi_A^*(H_A)=H_A$. These normalizations are incorporated in the constant bases of the preceding lemma. With $s>0$ put
\[
 P_A(s)=s^2(s^2+S_A S_A^*)^{-1},\qquad
 Q_A(s)=s^2(s^2+S_A^* S_A)^{-1},\quad p=s^{\alpha_A}.
\]
Their traces are comparable to $p$. The two normalized matrices $P_A(s)/p,Q_A(s)/p$ admit finite linear representations on reduced strings with the following properties.
\begin{enumerate}
\item The initial rows, final columns and letter matrices converge as $s\downarrow0$. The limiting letter matrices are triangular with diagonal tuples $A$ and $A^\vee$, in some order.
\item Writing $L_w$ for products of the letter matrices over reduced strings, for fixed $C$ and $0<\theta<1$ independent of small $s$,
\[
                 \sum_w\|L_w\|^2\le C/p,\qquad
                   \|L_w\|\le C\theta^{|w|}.
\]
\item The limiting coefficient at $w$ for $P_A(s)/p$ is a positive constant independent of $w$ times
\[
                    \sum_{xy=w} A_{x^{-1}}^* H_A A_y .
\]
Here the splits are of the reduced string, without cancellation. For $Q_A(s)/p$ the corresponding formula is $\sum_{xy=w} A_x A_{y^{-1}}^*$.
\end{enumerate}
\end{lemma}

\begin{proof}\pf{green}
Use the doubled tree resolvent in Section~\ref{III:expansion}, with
\[
 D_a=\operatorname{diag}(A_a,A_{\bar a}^*),\quad
 J=\begin{pmatrix}0&I\\I&0\end{pmatrix},\quad
 \mathcal G=(I+isJ-\sum D_a a)^{-1}.
\]
Write $G$ for its constant coefficient and $G_a$ for the neighbour Green matrix with the edge to its parent removed. Then for $w=a_1\cdots a_l$ reduced,
\[
         \widehat{\mathcal G}(w)=G (D_{a_1}G_{a_1})\cdots(D_{a_l}G_{a_l}).
\]
This follows by successive Schur complementation along the path. By the dilation formula its upper right and lower left blocks are $-iQ_A(s)/s$ and $-iP_A(s)/s$. Also $\|\mathcal G\|_2^2=O(p/s^2)$ by the singular distribution. Put $m=p/s$. The difference from the affiliated inverse at zero has $L^1$ norm $O(m)$, since for the self-adjoint dilation one integrates $s/(x\sqrt{x^2+s^2})$ against the positive singular law. Indeed, with $dN(x)$ the positive singular law and $\alpha_A\in(1,2)$,
\[
 \int_{(0,s]}\frac{dN(x)}{x}
  +s\int_{(s,\infty)}\frac{dN(x)}{x^2}
 \le C\left(s^{\alpha_A-1}+s\int_s^1x^{\alpha_A-3}\,dx+s\right)=O(m).
\] The inverse at zero has coefficients $I,D_a$ at $e,a$. The $L^1$ bound therefore gives
\[
 G=I+O(m),\quad D_{\bar a}G_{\bar a}=G^{-1}\widehat{\mathcal G}(\bar a)
 =D_{\bar a}+O(m),\quad G_a^{-1}=G^{-1}+D_{\bar a}G_{\bar a}D_a=I+O(m).
\]
The last equality uses $D_{\bar a}D_a=0$.

The first order equation for $\Delta=G-I$ is $\Delta-\sum D_a\Delta D_{\bar a}=O(s+m^2)$. Thus the lower left block of $\Delta/m$ tends to $-i$ times a positive multiple of $H_A$, and the upper right to $-i$ times a positive multiple of $I$. In fact, with $R_s=i\Delta_{21}/m$,
\[
  \|R_s-\Phi_A^*R_s\|\le C(s/m+m)\to0,\qquad
  \Tr R_s=\frac1p\int\frac{s^2}{s^2+x^2}\,dN(x)
  \longrightarrow c_A\alpha_A\int_0^\infty\frac{u^{\alpha_A-1}}{1+u^2}\,du ,
\]
where $N(x)\sim c_A x^{\alpha_A}$. The fixed line is simple and the trace
fixes the multiple. The same argument for $i\Delta_{12}/m$ uses $\Phi_A$. For the lower left representation conjugate by $\operatorname{diag}(mI,I)$, multiplying that block by $1/m$, and extract it with the factor $i$. For the upper right use the opposite conjugation. All letter matrices converge by
\[
                G_a=I+\Delta-D_{\bar a}\Delta D_a+O(m^2).
\]
The subtracted term vanishes after left multiplication by $D_a$. The off-diagonal coefficient of the resulting triangular product gives precisely the stated split sums. For example, conjugation for the lower left can equivalently be written explicitly as
$\operatorname{diag}(mI,I)\,\mathcal G\,\operatorname{diag}(m^{-1}I,I)$.
Plancherel and the bounded inverse of the conjugated constant coefficient bound the total squared norm of the internal products by $C m^{-2}p/s^2=C/p$.

For exponential decay first consider $A$. The identities $\sum A_a A_a^*=I$ make the maps $A_a^*$ jointly isometric into their direct sum. If no fixed length gave strict contraction for every product, compactness and a subsequence would give a unit vector following a single path without norm loss forever. At every step all other letters kill that vector. Vectors following distinct infinite itineraries are orthogonal by iterating the joint isometry. The successive tails therefore have eventually periodic itineraries. On the subspace following one periodic itinerary the return is isometric, so choose an eigenvector there. Its successive images over a minimal period span an invariant space for the adjoint tuple and hence the whole space. They are orthogonal and their images have unit norm. Thus $M_A$ is a unitary weighted permutation of basis vectors by group letters. Its nonzero moments vanish since all positive powers have strictly positive reduced length. This would give exponent one, a contradiction. We have exponential decay for individual products of $A$ and hence also $A^\vee$. The limiting triangular products inherit it by convolution with at most one off-diagonal transition. A common length with all reduced products contractive persists for small $s$ by continuity, proving the second bound.
\end{proof}

\subsection{Comparison with radial inverses}\label{III:radcomp}
The same assertions, with $p$ replaced by $1-r^2$ and possibly different positive constants, hold for
\[
          (1-r^2)(I-rM_A)^{-*}(I-rM_A)^{-1}
\]
in place of $P_A(s)/p$, and for the reversed product in place of $Q_A(s)/p$, as far as the limiting representation and individual exponential decay are concerned. Indeed its coefficient at $w$ is
\[
       r^{|w|}\sum_{xy=w} A_{x^{-1}}^*
          \left((1-r^2)(I-r^2\Phi_A^*)^{-1}(I)\right) A_y .
\]
This follows by separating the common cancelled prefix in the two inverse series. A forbidden junction contributes zero automatically. The middle matrix tends to a positive multiple of $H_A$ by simplicity of the fixed line. The reverse formula uses $\Phi_A$ and $I$. The split sum is a triangular realization, obtained by placing the middle matrix at each possible transition between the two diagonal letter products, including the initial and terminal splits. Only these limiting formulas and the exponential bound will be used for the radial comparison.
\section{Two trace estimates}
\begin{proposition}\label{III:traces}
For a pair attaining $\alpha$ and satisfying \eqref{III:condition}, put $P=P_A(s)$, $Q=Q_B(t)$, $p=s^{\alpha_A}$ and $q=t^{\alpha_B}$. Uniformly as $s,t\downarrow0$,
\[
       \Tr_\tau(P F Q F^*)\sim c p q,\qquad
       \Tr_\tau(P F Q F^* P F Q F^*)\le C p q(p+q),
                   \qquad c>0 .
\]
\end{proposition}
\begin{proof}\pf{traces}
In both traces first use the normalized $P/p,Q/q$. The intermediate factors $F(r)$ have continuous finite linear representations on reduced words whose internal products have exponentially decaying squared shell sums uniformly near one. To see this directly, group all subcritical indices between the two chosen indices into one block. Its diagonal components have subcritical radius and its upper triangular powers decay exponentially in operator norm. Its reduced coefficient products consequently have exponentially decaying shell sums of squares by Plancherel. The path formula for $F(r)$ has either a single letter or this inverse multiplied by one letter on each side. Multiplication by fixed letters preserves the stated representation property. On words of length at least three one tests the first and last letters for cancellation, removing or prepending and appending bounded strings in the coefficient formula. This uses just finite initial and terminal states, with the old matrices acting on the middle string. Handle shorter words by nilpotent states. The same bounds hold for adjoints, using inversion and transposition. Here the intermediate subcritical block can be taken to be the final outer block of the first layer and the initial outer block of the second, with their connecting block. It is a contiguous subquotient after ordering the chosen critical blocks last in the first direct sum and first in the second.

\subsection*{Summation on the tree}
Expand a trace around the identity and join the successive marked partial products by their minimal subtree in the right Cayley graph, as in Lemma~\ref{III:trees}. Suppress unmarked degree-two vertices. The finitely many possible shapes include all identifications of marked vertices. Fix the endpoint letters of each nonempty edge string subject to the local distinctness rule, and expand all matrix indices at the retained vertices. Every edge string occurs at least twice, with equal numbers in either direction. The sums over its possible labels now separate by edge. At fixed positive $s,t$ they are absolutely convergent by the squared product bounds, Cauchy--Schwarz and the individual bounds. To justify the trace expansion for the bounded matrices one may first damp every factor by a further length multiplier $\rho^{|w|}$ with $0<\rho<1$. The damped homogeneous expansions converge absolutely in operator norm by the length bound. Let $\rho\uparrow1$ using the absolute edge sums and convergence in every finite $L^p$ space.

If the edge carries at least three critical traversals, the sum is uniformly absolutely convergent. Indeed the individual products decay exponentially. For two of the traversals one needs a uniform polynomial bound on their squared shell sums. At the limiting representations this follows from power boundedness of the irreducible diagonal maps, the finite triangular form and convolution of shell norms. For nearby representations a uniform subexponential bound with any prescribed positive rate suffices. It follows by taking a fixed large power in the submultiplicative sequence of square roots of shell sums of squared operator norms. Submultiplicativity uses the unique split of a reduced word and omission of the forbidden junctions. Continuity at that fixed power proves the bound. Use Cauchy--Schwarz on two traversals and the exponential bound on a third. When an edge carries a subcritical factor the same argument uses its exponentially decaying squared shell sum and the subexponential bound for one other traversal. These estimates give continuous limits for such edges.

For precisely two traversals, one of each critical type, the edge sum has a continuous limit even if absolute convergence is lost at the limiting parameters. It is a matrix geometric sum on the two internal spaces, one product being read backwards with inverted letters. Without the first and last letter restrictions, a single step on this space is the map
\[
                         L\longmapsto\sum_a U_a L V_{\bar a}
\]
for the two families of letter matrices. Retain the last letter in the state to exclude immediate reversal. At the limit the enlarged operator is triangular with diagonal systems of the same form using $A$ or $A^\vee$ and $B$ or $B^\vee$. On such a system the enlarged operator has no eigenvalue one. Indeed in the sum of two successive steps the prohibited product is already zero. More explicitly, for the step matrices $T_a$ on the tensor space we have $T_a T_{\bar a}=0$. A fixed family $v_a=T_a\sum_{b\ne\bar a}v_b$ would therefore have $v_a=T_a\sum_b v_b$, giving a nonzero fixed vector of the unrestricted sum if the family were nonzero.

For irreducible critical diagonal tuples $U,V$, unitalize $U$ and $V^\vee$ by separate similarities. The unrestricted map now has the form $\sum U_a L (V_a^\vee)^*$. A nonzero fixed $L$ gives an intertwiner. Put $U=[U_a]_a$, $W=[V^\vee_a]_a$ and $\mathcal L=I\otimes L$. Since $UU^*=WW^*=I$ and $U\mathcal L W^*=L$, one has
\[
 \Phi_U(LL^*)-LL^*
   =U\mathcal L(I-W^*W)\mathcal L^*U^*\ge0 .
\]
Pairing with the faithful adjoint fixed matrix gives zero. Thus
$\mathcal L^*U^*=W^*L^*$ and $U_a L=L V_a^\vee$ for each $a$. The kernel
and range are invariant, so irreducibility forces equivalence. This contradicts \eqref{III:condition}. Thus the geometric resolvent at one is regular. Restricting first and last letters merely fixes the endpoint matrices, treating length one separately. At positive parameters the sum agrees with this resolvent by taking the Abel limit of the absolutely converging series. This also proves continuous dependence at the limiting parameters.

Figure~\ref{III:cuts} shows the remaining case. The fourth trace also allows an edge carrying just the two $P$ factors, costing at most $C/p$ by Cauchy--Schwarz, or just the two $Q$ factors, costing $C/q$. There can be at most one such edge altogether. A cut with just the two $P$ traversals fixes the partition of the cyclic list of marked vertices into the two intervening arcs. Two different edges of the reduced tree cannot give this same partition. The two partitions for $P$ and $Q$ cross since their traversals alternate, whereas cuts of one tree are compatible. Restoring normalization gives
\[
 \Tr_\tau((P F Q F^*)^2)\le C p^2q^2(1+p^{-1}+q^{-1})\le C'pq(p+q).
\]

\subsection*{Positivity of the second trace}
In the second trace neither of the exceptional cuts is possible. Its normalized limit is thus finite. It depends only on the limiting Fourier coefficients of the individual factors. Indeed insert the extra damping $\rho$ above. For $\rho<1$ the limiting edge sums converge absolutely by the subexponential bounds and hence depend only on the coefficients. For mixed pairs regularity of the geometric resolvent gives continuity up to $\rho=1$ jointly with the other parameters. The remaining sums are uniformly summable. Thus two representations with identical limiting Fourier coefficients give the same limit.

Use the radial comparisons of Section~\ref{III:radcomp} for the two factors, and $F(r)$ in place of $F$. Up to a strictly positive constant the new limit is
\[
             \lim_{r\uparrow1}(1-r^2)^2
             \|(I-rM_A)^{-1} F(r)(I-rM_B)^{-1}\|_2^2 .
\]
This is strictly positive by Lemma~\ref{III:layers}. This proves the first assertion.
\end{proof}
\section{Integrability}
\begin{proof}[Proof of Theorem~\ref{III:pair}]\pf{pair}
Take a pair attaining the threshold as in Lemma~\ref{III:layers}. Put $\beta^{-1}=\alpha_A^{-1}+\alpha_B^{-1}-1/2$. For the upper bound on integrability, let $p=q\downarrow0$ in Proposition~\ref{III:traces} and set $K=P^{1/2}F Q^{1/2}$. Then
\[
              \|K\|_2^2\ge c p^2,\qquad \|K\|_4^4\le C p^3.
\]
For $1<h<2$ interpolation gives
\[
 \|K\|_h^h\ge
 \frac{(\|K\|_2^2)^{(4-h)/2}}{(\|K\|_4^4)^{(2-h)/2}}
 \ge c_h p^{4-h-3(2-h)/2}=c_h p^{1+h/2}.
\] Since $F=S_A Y S_B$, multiplication by $P^{1/2}S_A$ and $S_B Q^{1/2}$ costs at most $s,t$ respectively in operator norm. Thus if $Y\in L^h$,
\[
                 \|Y\|_h^h\ge c_h p^{1-h/\beta}.
\]
This excludes every $h>\beta$ in the indicated interval and in particular excludes $\beta=1$.

For the reverse bound decompose the two inverse singular spectra in dyadic intervals for the singular values of $S_A,S_B$. Write $E_s$ for the projection of $|S_A^*|$ on $(s/2,s]$ and $G_t$ for the projection of $|S_B|$ on $(t/2,t]$. Polar decomposition shows that a corresponding piece of $Y$ has $L^h$ norm at most $4(st)^{-1}\|E_s F G_t\|_h$. By positivity and cyclicity,
\[
 \|E_s F G_t\|_2^2
 =\Tr_\tau(E_s F G_t F^*)\le4\Tr_\tau(P F Q F^*)\le C p q,
 \quad E_s\le2P,\quad G_t\le2Q .
\] Its support trace is at most $C\min(p,q)$. Hence the piece costs at most
\[
           C\,p^{1/2-1/\alpha_A}q^{1/2-1/\alpha_B}
                        \min(p,q)^{1/h-1/2}.
\]
The same estimate with an enlarged constant holds for the finitely many larger scales on either side by boundedness of $F$ and the support trace on the small side. For $p\le q$ the sum is bounded by
\[
 C\sum_p p^{1/h-1/\alpha_A}\sum_{q\ge p}q^{1/2-1/\alpha_B}
 \le C'\sum_p p^{1/h-1/\beta}<\infty
 \qquad(1<h<\beta)
\]
since $\alpha_B<2$. Interchange the indices for $q\le p$. The rectangular partial sums converge to $Y$ in measure by the spectral theorem, so the norm convergence proves membership. This establishes the formula and the listed alternatives.
\end{proof}

\begin{corollary}\label{III:exception}
Any exponent in $(1,6/5]$ outside $\{12/11,6/5\}$ requires a coupling of equivalent critical tuples, possibly after reversing letters and taking adjoints. Every pair attaining such an exponent has this property.
\end{corollary}
\begin{proof}\pf{exception}
If one attaining pair satisfies \eqref{III:condition}, its two exponents belong to
$\{4/3,3/2\}$. The three reciprocal sums in Theorem~\ref{III:pair} are $1$, $11/12$ and $5/6$. The first is excluded by $\alpha>1$.
\end{proof}

The obstruction in the proof can be located in the sum over one edge. A common fixed matrix gives a pole at one for the transfer reading one factor in each direction. The coefficient of that pole depends on the intermediate matrix. In particular the two norm estimates cannot be inferred from the individual exponents alone.

\begin{research}\label{question-3}
For equivalent critical tuples, does integrability above one of a coupling with a second-order radial pole force the same reciprocal formula?
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{IV}{Rectangular pencils and the Loewy filtration}{unitIV}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\spc}{\operatorname{spec}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{IV:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{IV:#1}, \hyperref[IV:proof:#1]{proof on p.~\pageref*{IV:proof:#1}}}

\section{A pencil of length two}
Let $u$ be a Haar unitary. The two singular values of
\[
 T(u)=\begin{pmatrix}1-u&1\\0&1-u\end{pmatrix}
\]
have product $|1-u|^2$ pointwise on the circle. The larger one is between
$1$ and $3$, so $\tau$-mass below $s$ for the smaller one is of order
$s^{1/2}$. Replace the two variables $1,u$ by sums of two fresh Haar letters each.
The coefficient spaces have the same tight filtration, but the exponent becomes $2/3$.

Use $\Tr_\tau$ for ordinary matrix trace times the group trace.

For $p$ by $n$ matrices $A_i$ put $A(V)=\sum A_i V$ on column subspaces. Let $d$ be the maximum of $\dim V-\dim A(V)$. Supermodularity gives least and greatest maximizers $V_-,V_+$. Write $W_\pm=A(V_\pm)$. The induced tuple
\[
                          V_+/V_-\longrightarrow W_+/W_-
\]
is square and full, meaning $\dim A(V)\ge\dim V$ on the quotient. Equality defines tight subspaces. In this section a full square tuple is simple if only zero and the whole space are tight. Let $k$ be the shortest length of a tight filtration of this quotient with each layer a direct sum of simple tuples in suitable row and column bases. An empty quotient has length zero.

\begin{maintheorem}\label{IV:bclass}
Let $T=\sum A_i\otimes x_i$ where each $x_i$ is a standard semicircle or the sum of at least two free Haar unitaries and all the underlying letters are free. The column kernel dimension is $d$. An empty quotient gives a gap above zero. Otherwise
\[
           N_T(s)=\Tr_\tau 1_{(0,s]}(|T|)\sim c s^{2/(k+1)},\quad c>0.
\]
Single Haar letters are allowed as well if their matrices $P_i$ below satisfy $P_i\le(1/2-\epsilon)I$ for some $\epsilon>0$ and all small $t>0$.
\end{maintheorem}
The full Hermitian semicircular result is due to Kargin \cite[Theorems A and B]{b34-kar}. We include the argument treating rectangular kernels and the Haar contribution.

\setcounter{tocdepth}{1}
\Needspace{13\baselineskip}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Subject & Result and proof\\\midrule
Loewy length & Theorem~\go{bclass} determines the exponent above the kernel.\\
Fixed word support & Theorem~\go{bdecide} gives a finite decision procedure.\\
Outer blocks & Lemma~\go{bcut} gives a uniform lower bound under strict expansion.\\
Energy & Lemma~\go{energy} identifies the minimizing changes of basis.\\\bottomrule
\end{tabularx}
\end{center}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
\definecolor{sea}{HTML}{19656E}
\definecolor{amber}{HTML}{995313}
\foreach \x/\w/\v/\a in {0/{\delta}/{\delta^{-1}}/1,2.8/{1}/{1}/2,5.6/{\delta^{-1}}/{\delta}/3}{
\node at (\x,3.85) {$\w$};
\node[draw=sea,circle] (x\a) at (\x,3) {$W_{\a}$};
\node[draw=sea,circle] (y\a) at (\x,.5) {$V_{\a}$};
\node at (\x,-.35) {$\v$};
\draw[->,thick,sea] (y\a)--node[left]{$1$}(x\a);}
\draw[->,thick,amber] (y2)--node[above,sloped]{$\delta$}(x1);
\draw[->,thick,amber] (y3)--node[above,sloped]{$\delta$}(x2);
\draw[->,dashed,black!70] (y3) to[bend left=12] node[below,sloped,fill=white,inner sep=1pt] {$\delta^2$}(x1);
\node at (10.45,3.7) {$k=3,\qquad \delta=t^{1/4}$};
\node at (10.45,2.18) {$\displaystyle S A_i R^{-1}=
 \begin{pmatrix}
 *&\delta *&\delta^2 *\\0&*&\delta *\\0&0&*
 \end{pmatrix}$};
\node at (10.45,.42) {$t\delta^{-2}=\delta^2=\sqrt t$};
\node at (10.45,-.30) {penalty and squared adjacent terms};
\end{tikzpicture}
\caption{A three-layer filtration. The upper labels are the row scales and the lower labels the inverse column scales. Their products leave diagonal blocks unchanged. Two consecutive links cost $\delta$ each. A nonzero product of two radical elements forces this scale in the reverse bound.}\label{IV:chain}
\end{figure}
\section{Bounded elimination for arbitrary single letters}
Expand the sums by repeating coefficients, leaving $A(V)$ unchanged. Take $e_i=1$ for a Haar letter and $0$ otherwise. For the Hermitian dilation $H$ with upper right block $T$ and zero diagonal let $X,Y$ be the two partial trace diagonal blocks of $(tI-iH)^{-1}$, $t>0$. Schur complements on the rooted word tree give
\begin{align*}
 X^{-1}&=tI+\sum_i A_iY_i A_i^*,& Y^{-1}&=tI+\sum_i A_i^*X_i A_i,\\
 X_i^{-1}&=X^{-1}-e_i A_iY_i A_i^*,&
 Y_i^{-1}&=Y^{-1}-e_i A_i^*X_i A_i .
\end{align*}
A Haar edge forbids immediate return in the detached branch. A semicircle retains every child by the monic Chebyshev recurrence, with a separate parent term. The positive solutions are unique since two systems comparable within a factor $a>1$ in both orders improve that factor strictly on substitution by the term $tI$. Hence all are semialgebraic. Put
\[
 P_i=X^{1/2}A_iY_i A_i^*X^{1/2},\qquad Q_i=Y^{1/2}A_i^*X_i A_iY^{1/2}.
\]
Their sums are $I-tX,I-tY$. Equal Haar copies have equal $P_i$, so each repeated copy has $P_i<I/2$.

\begin{lemma}\label{IV:bcut}
If $\dim A(V)>\dim V$ on every nonzero subspace, $T$ is bounded below even with arbitrary single Haar letters.
\end{lemma}
\begin{proof}\pf{bcut}
Put $C_i=Y^{1/2}A_i^*X_i^{1/2}$ and $D_i=X_i^{-1/2}X^{1/2}$. The branch equations give
\[
 CC^*=\sum_i Q_i=I-tY,\qquad D_i^*D_i=I-e_iP_i .
\]
For $e_i=1$, put $Z_i=X_i^{1/2}A_iY_i^{1/2}$. Then
\[
 D_iD_i^*=(I+Z_iZ_i^*)^{-1}
 =I-Z_i(I+Z_i^*Z_i)^{-1}Z_i^*=I-C_i^*C_i .
\]
For $e_i=0$ one has $D_i=I$ and $C_i^*C_i=P_i$. If $\sum A_i^*v_i=0$ and $w_i=X^{-1/2}v_i$, then $(D_iw_i)_i$ belongs to $\ker C$. Compress the projection inequality $P_{\ker C}\le I-C^*C$ at coordinate $i$ and conjugate by $D_i^{-1}$ to get
\[
 |\langle h,w_i\rangle|^2\le
 \langle h,(I-(1-e_i)P_i)h\rangle
          \sum_j\langle w_j,(I-e_jP_j)w_j\rangle .
\]
Write $a=\Tr X^{-1}$. If $t/a\to0$ along a sequence, pass to $W=\lim X^{-1}/a$ and limiting $P_i$. On $E=(\ker W)^\perp$ their compressions $H_i$ sum to the identity because $W^{1/2}(I-\sum P_i^{\rm lim})W^{1/2}=0$. Put $K=\ker W$, $J=\sum A_i^*K$, $r=\dim E>0$. Dividing the inequality by $a$ yields it on $E$ for $z_i=W^{1/2}v_i$ with $P_i$ replaced by $H_i$. More explicitly the limiting relation space is
\[
 \mathcal R=\ker\left(E^b\longrightarrow\C^n/J,\quad
 (z_i)\longmapsto\sum_i A_i^*(W|_E)^{-1/2}z_i+J\right).
\]
Each relation modulo $J$ lifts by adding vectors in $K$ to the $v_i$.
Consequently $\dim\mathcal R\ge br-n+\dim J$ for $b$ letters.
Put $F_i=(I-e_iH_i+\epsilon I)^{1/2}$ and let $\Pi$ project onto
$(\bigoplus_i F_i)\mathcal R$. Applying the limiting inequality to $F_i h$ gives
\begin{align*}
 \langle h,\Pi_{ii}h\rangle
 &=\sup_{0\ne z\in\mathcal R}
   \frac{|\langle F_i h,z_i\rangle|^2}{\sum_j\|F_jz_j\|^2}
 \le \langle h,F_i(I-(1-e_i)H_i)F_i h\rangle,\\
 br-n+\dim J&\le\Tr\Pi\le\sum_i\Tr(I-H_i)+O(\epsilon)
 =(b-1)r+O(\epsilon).
\end{align*}
For the zero relation space the compression is zero. Letting $\epsilon\downarrow0$
gives $\dim J^\perp\ge r>0$, whereas $A(J^\perp)\subset E$ has dimension at most $r$.
This contradicts strict expansion.

Thus $X^{-1}=O(t)$ and $X_i\ge X$. Omitting one Haar coefficient leaves $\sum_{j\ne i} A_j^*A_j$ positive definite by strict expansion on lines. Consequently $Y_i=O(t)$. The matrices $x_i=tX_i,y_i=Y_i/t$ are uniformly bounded and uniformly positive by both equations. Their limits exist by semialgebraicity. Put $c_{ij}=1-e_i\mathbf1_{i=j}$. The scaled equations are
\[
 x_i^{-1}=I+\sum_j c_{ij}A_jy_jA_j^*,\qquad
 y_i^{-1}=t^2I+\sum_j c_{ij}A_j^*x_jA_j.
\]
At $t=0$ a variation $-y_j\le\dot y_j\le y_j$ gives
\[
 - (x_i-x_i^2)\le\dot x_i
 =-x_i\Big(\sum_j c_{ij}A_j\dot y_jA_j^*\Big)x_i\le x_i-x_i^2 .
\]
Thus the row derivative has norm at most $\max_i\|I-x_i\|<1$ in the relative
norms $\max_i\|x_i^{-1/2}\dot x_i x_i^{-1/2}\|$ and their $y$ analogues.
The column derivative has norm at most one. Apply the analytic implicit function theorem to the composition. Hence $\Tr Y/t=\Tr_\tau(t^2+T^*T)^{-1}$ extends analytically in $t^2$ through zero. Stieltjes inversion gives the gap and excludes a kernel.
\end{proof}

Use bases adapted to the two maximizers. The last diagonal block is strictly expanding by maximality. The adjoint of the first is too. Indeed a nonzero $U\subset W_-$ with $\dim\sum A_{i,11}^*U\le\dim U$ gives a proper column subspace of $V_-$ mapping into $W_-\ominus U$ with defect at least $d$, contradicting minimality. The first block has a bounded right inverse and the last a bounded left inverse. Bounded invertible row and column operations thus separate the three blocks.

On a simple square block $\Tr X=\Tr Y=m(t)$. Necessarily $t/a\to0$ since $X\ge cI/t$ would give $Y=O(t)$ and contradict equality of traces. The preceding $W$ argument now forces $J^\perp$ to be the entire column space by simplicity. Thus $W$ is invertible and $X$ has bounded condition number by compactness. The dual argument applies to $Y$. Both are comparable to $m(t)I$, so $X^{-1}\ge\sum A_iY A_i^*$ bounds $m(t)$ above. This proves injectivity, dense range and $N_T(t)\le2t\Tr Y=O(t)$ on every simple block. Triangular assembly preserves injectivity and dense range on the full middle quotient. Only the first block contributes to the kernel, giving $d$.

In particular a direct sum of simple middle blocks has positive mass $O(t)$ below $t$.
An exponent below one therefore forces a nonsplit extension in the middle quotient.

In orthogonal bases for the two flags this elimination uses
\[
 T=\begin{pmatrix}T_-&B&C\\0&T_0&D\\0&0&T_+\end{pmatrix},\quad
 T_-R_-=I,\quad L_+T_+=I .
\]
Subtract the first column times $R_-B,R_-C$ from the next two columns,
then subtract $DL_+$ times the last row from the middle row.
A fresh free generator $v$ makes the constant term of an affine pencil a separate letter in the basis $v,vu_i$.
Schur complements with identity and letter pivots extend this reduction to all group polynomial matrices.
\section{The smaller root}
Put $B_i=X^{1/2}A_iY^{1/2}$. Direct inversion gives $B_i B_i^*=P_i(I-e_iP_i)$ and $B_i^* B_i=Q_i(I-e_iQ_i)$. The two spectral resolutions match on the nonzero spaces by the singular value decomposition of $X_i^{1/2}A_iY_i^{1/2}$, with squared singular value $\sigma^2$ corresponding to $\sigma^2/(1+\sigma^2)$ for Haar. Set $h_i(0)=0$. Use derivative one for semicircles and
\[
        h_i'(x)=2/(1+\sqrt{1-4x}),\qquad 0\le x\le 1/4
\]
for Haar letters, extended constantly thereafter. For single Haar letters extend constantly already from $1/4-\epsilon^2$. Thus $1\le h_i'\le2$ and $h_i(x)-x$ is convex nondecreasing.

\begin{lemma}\label{IV:energy}
For invertible row and column changes $S,R$ let $F(t)$ be the infimum of
\[
 E_t=\sum_i\Tr h_i(|S A_i R^{-1}|^2)
      +t(\|S\|_{\rm HS}^2+\|R^{-1}\|_{\rm HS}^2)
       -2\log|\det S|+2\log|\det R|.
\]
It is attained at $S=X^{1/2},R=Y^{-1/2}$ under the single-letter hypothesis of Theorem~\ref{IV:bclass}, and $F'(t)=\Tr X+\Tr Y$ for small $t>0$.
\end{lemma}
\begin{proof}\pf{energy}
For a Haar coefficient, write $\lambda\le1/2$ for an eigenvalue of $P_i$. Then
\[
 x=\lambda(1-\lambda),\quad
 xh_i'(x)=\frac{1-\sqrt{1-4x}}2=\lambda .
\]
For a single letter, $x\le1/4-\epsilon^2$. The column identity follows from the same singular decomposition. Now varying these by left multiplication by $e^{aH},e^{aK}$ with Hermitian exponents gives a convex function of real $a$. Sums of the first $j$ log singular values up to rank are convex by three lines on exterior powers. Apply weak majorization with the increasing convex functions $u\mapsto h_i(e^{2u})$. Norm costs are convex and determinant terms affine. The variation divided by two is
\[
    \Tr H(\sum P_i+tX-I)-\Tr K(\sum Q_i+tY-I)=0
\]
since $x h_i'(x)$ recovers the smaller root. Polar decomposition makes these paths sufficient. For $h>0$ the minimizing inequalities give
\[
 \Tr(X(t+h)+Y(t+h))\le\frac{F(t+h)-F(t)}h
 \le\Tr(X(t)+Y(t)).
\]
The resolvent is continuous for $t>0$. The left difference works likewise.
\end{proof}

\section{The cost of a filtration}
On a nonempty full square quotient pick $q,Z_i$ with $M=\sum A_i\otimes Z_i$ invertible by \cite[Theorem 1.4]{ggow}. In the amplified column space let $\mathcal A$ be generated by
\[
 I\otimes E_{ab},\quad M^{-1}(I\otimes E_{ab})M,\quad
                   M^{-1}(A_i\otimes E_{ab}).
\]
An invariant subspace is $V\otimes\C^q$, with image under $M$ of the form $W\otimes\C^q$ and $A(V)\subset W$, hence equality by fullness. Conversely tightness gives invariance. This commutes with quotients and direct sums. Thus $k$ is the nilpotency index of the radical $J$ of $\mathcal A$. It annihilates simple quotients, and successive images of its powers give semisimple layers since $\mathcal A/J$ is semisimple.

\begin{proof}[Proof of Theorem~\ref{IV:bclass}]\pf{bclass}
Write $\mathcal E_t(S,R)$ for the energy in Lemma~\ref{IV:energy}. We first estimate it on the full square quotient. For fixed orthonormal flags make $S,R$ upper block triangular by left unitaries. Pinching bounds the energy below by the sum of diagonal energies plus the squared norms of all strictly upper coefficient blocks. Indeed pinching averages simultaneous signs, the trace cost for $h_i(x)-x$ is convex in the matrix by singular value majorization, and the linear part gives the squares.

\[
 \mathcal E_t(S,R)\ge
 \sum_j\mathcal E_t(S_{jj},R_{jj};A_{jj})
 +\sum_{i,j<l}\|(SA_iR^{-1})_{jl}\|_{\rm HS}^2.
\]
\subsection*{A simple factor}
On a simple block bounded zero-scale energy bounds the two changes and their inverses modulo a common scalar. Normalize $|\det R|=1$. The invertible substitution gives $\sum\|S A_i R^{-1}\|_{\rm HS}^2\ge c|\det S|^{2/n}$ by the determinant bound on $(S\otimes I)M(R^{-1}\otimes I)$. Thus $|\det S|$ is bounded above and away from zero and transformed coefficients are bounded. If the largest absolute log singular value diverges, divide all log singular values by it and pass to limiting intermediate singular bases and weights $x_j,y_l$, each list summing to zero. A nonzero coefficient entry requires $x_j\le y_l$. Columns of weight at most $u$ map into rows of weight at most $u$. Fullness and equal sums force equal ordered lists and simplicity forbids a proper nonempty level. This contradicts normalization and proves attainment.

\subsection*{The upper bound at a repeated root}
Minimize the simple diagonals after splitting each semisimple layer by fixed bases. Multiply both bases of layer $j$ in triangular order by $t^{(k+1-2j)/(2(k+1))}$. Write $\delta=t^{1/(k+1)}$. The weights give, as in Figure~\ref{IV:chain},
\[
 (S A_i R^{-1})_{jl}=\delta^{l-j}(S_0 A_i R_0^{-1})_{jl},\qquad
 t(\|S\|_{\rm HS}^2+\|R^{-1}\|_{\rm HS}^2)=O(t\delta^{1-k})=O(\delta^2).
\] The trace increase is $O(\delta^2)$, with one point to check at squared singular value $1/4$. At the diagonal minima the variation identities hold at $t=0$ with $P_i$ replaced by $B_iB_i^*h_i'(B_iB_i^*)$ for the minimizing coefficients, and similarly on columns. At $1/4$ two repeated copies exhaust their unit singular directions on both sides. All other letters vanish there. Simplicity makes this a one-dimensional summand occupying the whole simple block. For each such pair eliminate the first-order links between adjacent copies of these scalar blocks by upper row additions of order $\delta$. The pivot rows vanish in every other coefficient, so other first-order links are unchanged. Indeed write $B_i(\delta)=B_i^0+\delta B_i^1+O(\delta^2)$ and
$P_i^0,Q_i^0$ for the final and initial projections of the singular value $1/2$.
The row change on the final space is
\[
 I-\delta P_i^0 B_i^1 Q_i^0(B_i^0|_{\operatorname{im}Q_i^0})^{-1}P_i^0 .
\]
It is unit upper triangular and works for both equal copies. Hence $P_i^0 B_i^1 Q_i^0=0$
after the change and
\[
 Q_i^0[(B_i^0)^* B_i^1+(B_i^1)^* B_i^0]Q_i^0=0.
\] Those eigenvalues move by $O(\delta^2)$ by Schur elimination against the separated complement. On each other eigenvalue cluster the first variations sum to zero by the off-diagonal form, and the derivative is locally Lipschitz. Taylor expansion gives the asserted cost. Thus the infimum at zero equals the sum of the simple minima.

\subsection*{The reverse bound}
For the reverse bound put $\eta=E_t-\inf E_0$ small and use triangular bases for a simple filtration. Pinching bounds all strictly upper coefficients by $O(\sqrt\eta)$. The diagonal changes remain in compact sets modulo common scalars per pair. Thus $M'=(S\otimes I)M(R^{-1}\otimes I)$ and its inverse are bounded by their triangular forms, giving $\|R\|\le C\|S\|$. Conjugation by $R\otimes I$ replaces the algebra generators by those of the transformed tuple and $M'$. Their diagonals are bounded and upper blocks $O(\sqrt\eta)$. Each fixed radical element is a polynomial in them vanishing on every simple diagonal. A nonzero product of $k-1$ such elements, using the identity at $k=1$, gives
\[
          c\eta^{-(k-1)/2}\le\|R\|\|R^{-1}\|\le C\eta/t.
\]
Indeed for a fixed nonzero $Z=Z_1\cdots Z_{k-1}$ with $Z_j\in J$,
\begin{align*}
 \|Z\|&\le\|R\|\|R^{-1}\|\prod_j\|(R\otimes I)Z_j(R^{-1}\otimes I)\|\\
 &\le C\frac{\eta}{t}\,\eta^{(k-1)/2},
 \qquad\text{so}\quad \eta\ge c t^{2/(k+1)}.
\end{align*}

\subsection*{The outer rectangles}
On the last rectangle of size $a$ by $b$ use $S=t^{-1/2}S_0$, $R=t^{-1/2}R_0$. Subtracting $(a-b)\log t$ leaves the zero-scale energy plus $\|S_0\|_{\rm HS}^2+t^2\|R_0^{-1}\|_{\rm HS}^2$. Dropping the last term gives an attained minimum. Indeed if the largest absolute log singular value $L$ of the changes diverges in a bounded sublevel, positive log singular values of $S_0$ and transformed coefficients are $O(\log(2+L))$ because the negative log contribution is bounded below by $-2(a+b)L$. Normalized limiting weights therefore satisfy $x_j\le0$, $\sum x_j\ge\sum y_l$. Strict expansion implies $\#\{j:x_j\le u\}>\#\{l:y_l\le u\}$ whenever the right count is positive. Indeed with $n_x(u),n_y(u)$ the two counts,
\[
 -\sum x_j=\int_{-\infty}^0 n_x(u)\,du\ge\int_{-\infty}^0 n_y(u)\,du
 =\sum_l(-y_l)_+\ge-\sum_l y_l .
\]
The reverse inequality follows from the determinant terms. Equality and strict expansion give $x=y=0$, a contradiction. This also covers zero columns. Use the adjoint on the first rectangle. Thus the outer minima cost $O(t^2)$ above their logarithms and constants. Cross terms to the middle are $O(\delta)$, those between outer blocks $O(t)$. No outer repeated pair can saturate $1/4$ because one side has a strictly positive norm penalty. The cluster argument applies unchanged.

For $d'=p-n+d$ and $k>0$ this proves
\[
 F(t)-(d+d')\log t-c_0\asymp t^{2/(k+1)},\qquad
 F'(t)-(d+d')/t=2\int_{(0,\infty)}\frac{t}{t^2+x^2}\,dN_T(x).
\]
The derivative difference is semialgebraic and has a leading power. Integration forces its exponent to be $\alpha-1$, $\alpha=2/(k+1)$. Rescale $x=tu$ and the measure by $t^{-\alpha}$. The transforms against $(a^2+u^2)^{-1}$ converge for every $a>0$ to a positive constant times $a^{\alpha-2}$. For $\mu_t([0,u])=t^{-\alpha}N_T(tu)$ the bound at one gives $N_T(s)\le Cs^\alpha$.
Uniformly for $R\ge1$,
\[
 \int_R^\infty\frac{d\mu_t(u)}{a^2+u^2}
 \le C\sum_{j\ge0}(2^jR)^{-2}(2^{j+1}R)^\alpha
 =O(R^{\alpha-2}).
\] By uniqueness of Stieltjes transforms every vague limit is the same multiple of $u^{\alpha-1}du$. Taking the mass on $[0,1]$ proves the equivalent. The empty case follows by bounded elimination.
\end{proof}
\section{All word supports of bounded length}
\begin{maintheorem}\label{IV:bdecide}
For fixed sizes, generator count and finite list of allowed group words, the complex coefficient space admits an effective finite semialgebraic partition by kernel dimension and gap alternative or finite singular exponent. The test works simultaneously for all complex shifts.
\end{maintheorem}
\begin{proof}\pf{bdecide}
Border $T^*T-zI$, $\Im z>0$, by identity and letter pivots to form an affine pencil $L=A_0+\sum_{i>0}A_i u_i$ whose upper left inverse corner is $(T^*T-zI)^{-1}$. Use the product Schur complement and realize $u_i^{-1}$ by pivoting on $u_i$. Multiply by a fresh generator $v$ on the left and write $D=vL$ on the free letters $v,vu_i$. The identity coefficient of $L^{-1}=D^{-1}v$ is the coefficient of $v^{-1}$ in $D^{-1}$. It equals $\lim_{t\downarrow0}Y_0A_0^*X$ in the branch equations for $D$. Indeed the column value of the dilation resolvent $(tI-iH)^{-1}$ from the root row to this neighbour is $iY_0 A_0^*X$ by the equation with one source. The resolvent tends to $iH^{-1}$ in norm. Thus $G(z)=\Tr_\tau (T^*T-zI)^{-1}$ has semialgebraic graph by real quantifier elimination including the limit. The kernel dimension is $\lim_{y\downarrow0} y\Im G(iy)$ and is integral by the rectangular reduction.

For fixed parameters the holomorphic transform is algebraic. On a vertical subinterval both parts are semialgebraic and hence algebraic over the real coordinate. Continue the resulting complex algebraic relation analytically. Off finitely many poles, branch points and zeros of the leading coefficient its boundary values therefore extend analytically from above. By inversion the measure there has density $f(x)=\pi^{-1}\lim_{y\downarrow0}\Im G(x+iy)$. The exceptional set supports at most atoms. Set undefined or infinite limits to zero, obtaining a uniformly semialgebraic graph. Vanishing on an interval $(0,b)$ is precisely the gap alternative. Otherwise $f(x)\sim c x^\beta$ with $\beta>-1$ rational by Puiseux, giving exponent $2(1+\beta)$ for $|T|$.

Eliminate quantifiers on the graph of $f$ and discard identically vanishing polynomials after specialization. At each graph point some remaining boundary polynomial vanishes by empty interior. Near zero one fixed polynomial works by semialgebraicity. For a surviving polynomial $\sum_{a,b}c_{ab}x^a f(x)^b$, dividing by $x^{\min(a+b\beta)}$ shows
\[
 \sum_{a+b\beta=\min(a'+b'\beta)}c_{ab}c^b=0,
 \qquad
 \beta=\frac{a-a'}{b'-b}\quad\text{for two distinct minimizing pairs}.
\] The original finite list thus gives all possible exponents even at degenerate specializations. For each test existence of a positive finite limit of $x^{-\beta} f(x)$ by real quantifiers. This constructs the partition.
\end{proof}

\begin{research}\label{question-4}
For arbitrary single Haar letters, which positive singular exponents occur on the full quotient of a fixed Loewy length $k$ as the matrix size and the number of generators vary?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}